\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=1in,bottom=.99in,headheight=15pt,footskip=32pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,booktabs,array,xcolor,fancyhdr,microtype,enumitem}
\definecolor{ink}{HTML}{153750}\definecolor{link}{HTML}{006059}
\usepackage[colorlinks=true,urlcolor=link,citecolor=link,linkcolor=ink,
pdftitle={Quantum geometry from finite information storage and reversible symmetry},pdfauthor={Jared Tilton-Linder}]{hyperref}
\setlist{leftmargin=1.7em,itemsep=3pt,topsep=4pt}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\HH}{\mathbb H}\newcommand{\JH}{\mathbb H}
\newcommand{\WW}{\mathcal W}\newcommand{\mc}{\mathcal}\newcommand{\ind}{\boxtimes}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Herm}{\operatorname{Herm}}

\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries Quantum geometry from finite information\\[3pt] storage and reversible symmetry\par}
\vspace{12pt}
{\large Jared Tilton-Linder\par}
\vspace{4pt}
{\small\href{https://orcid.org/0009-0000-7085-6646}{ORCID 0009-0000-7085-6646}\quad\textperiodcentered\quad\href{https://github.com/jlinder8787/quantum-geometry-from-finite-storage}{GitHub repository}\quad\textperiodcentered\quad Version 1.1.0\quad\textperiodcentered\quad 3 January 2027\par}
\end{center}
\begin{abstract}
We study finite-dimensional probabilistic systems with independent preparations and unrestricted destructive binary tests. We assume that the number of pairwise perfectly distinguishable states grows at most exponentially with register size, allowing a different test for each pair. At arbitrarily large sizes a connected group of reversible symmetries acts transitively on individual pure states. Without assuming local tomography, we prove that the state cone of every fixed register is homogeneous and is a Euclidean Jordan cone. The proof uses a criterion for exact discrimination with finitely many copies to constrain the geometry of pure-state orbits. A rare auxiliary outcome then yields every infinitesimal change of normalization. With consistent permutations and private preparations, a condition excluding sectors and a two-cell phase test select ordinary complex matrix cones and tensor products. In this complex case local tomography follows, including within each cell when the composition rules extend to its constituents. Real quantum systems and an even Clifford algebra construction separate the two additional conditions. The finite-copy discrimination criterion (Lemma~2) has been formally verified in Lean~4.
\end{abstract}
\section{The result and the experiment}\label{sec:setting}

How much can one learn about the shape of a state space by counting the messages that many copies can hold? Consider a receiver who learns which two messages are in contention before choosing a binary test. An alphabet can be large in this sense even if no single measurement reads it \cite{Info}. The maximum such alphabet size is the information dimension. Our storage assumption bounds its logarithm per constituent. The distinction matters because the receiver will sometimes ask about just one relationship among many.

\begin{theorem}[Storage, symmetry and composition]\label{th:main}
Under the register rules below, G and P imply at every fixed cell width $b$ that
\[
       m_b\mathfrak{aut}(C_b)=E_b^* .
\]
Here the Lie algebra is that of the full group of linear cone automorphisms. Every cell cone is homogeneous and is a Euclidean Jordan cone. It is simple at the P widths.

For the tensor assertion suppose the cell supports four pairwise distinguishable states, automatic for two nonscalar wires. Under the additional composition rules, if N holds at all positive multiples of some fixed width, every cell cone is simple and the cells obey one of the three tensor laws in Theorem~\ref{th:tri}. Condition C selects ordinary complex matrix state spaces, effects and tensor products. For a cell consisting of two elementary wires, the wire rules then give this same conclusion for all finite lists of wires, including the original physical pair.
\end{theorem}

Homogeneity means transitivity on the interior by linear cone automorphisms, allowing normalization to change. These maps can be mathematical symmetries alone.
\subsection{Register rules}
For each finite labelled register of copies of a nonscalar cell $X$, there is a finite-dimensional real space $E_n$ with closed, pointed, generating cone $C_n$, mass $m_n$ strictly positive on $C_n\setminus\{0\}$ and compact normalized base $\Omega_n$. The empty register is the scalar system. A row is a real linear functional, an effect is a row in $[0,m_n]$ in the dual order and a pure state is an extreme point of the base. All normalized states can be supplied and all effects can be tested as destructive binary outcomes with their complements. Subnormalized states and branches use linear extension.

For each cut $S|T$ there are linear maps
\[
 E_S\otimes_\R E_T\xrightarrow{\ \iota\ } E_{S\cup T}
   \xrightarrow{\ \pi\ } E_S\otimes_\R E_T,\qquad
 \pi\iota=I,\qquad m_{S\cup T}=(m_S\otimes m_T)\pi .
\]
Write $x\ind y=\iota(x\otimes y)$ for independent insertion and $f\ind g=(f\otimes g)\pi$ for disjoint readings. Both products preserve positivity of the factors. Reading $g$ on $T$ leaves the state $(I\otimes g)\pi z$ on $S$, with discard given by $g=m_T$. Positive conditioning is required on arbitrary inputs. Products are associative and consistent under grouping, relabelling and deletion. Reducing an independent product to any subset gives the product of the corresponding reductions, with mass factors for discarded parts. The order of disjoint tests is immaterial. A test can be placed on any selected sublist. On correlated inputs its probability need not factor. Neither injectivity of $\pi$ nor positivity of $\iota\pi$ is assumed.

\paragraph{G (storage).}
Let $p_n$ be the largest size of a subset of $\Omega_n$ for which, for any two different members $x,y$, some effect $f$ satisfies $f(x)=1$, $f(y)=0$. This is finite since interval rows are uniformly bounded at fixed width and the base is compact. For some finite $K_0$ there are unbounded widths $n_j$ with $p_{n_j}\le K_0^{n_j}$. This concerns exact separation. A bound on the size of a jointly decoded code does not by definition give G.

\paragraph{P (pure states).}
At each width in an unbounded set $\WW$ a compact connected group of normalized linear order automorphisms is transitive on individual pure states. The set may miss all $n_j$. It suffices that the closure of connected reversible controls acts in this way. Maps and inverses are bounded on a normalized basis, so the closure is compact and still consists of automorphisms. We use only the group action on the state space at that width. Neither availability on extensions nor transitivity on ordered pairs is required.

\subsection{Additional composition rules and tests}
Relabellings transport the entire physical state, form an action and transport all sublist experiments on correlated inputs. All states may be supplied privately. Contracting independent private inputs first in disjoint tests gives the same joint row on \emph{every} old state as appending them and evaluating the tests together. Thus for $f$ on $SS'$ and $g$ on $TT'$,
\begin{equation}\label{private}
 (f\ind g)(w\ind y\ind z)=(f_y\ind g_z)(w),\quad
 f_y(x)=f(x\ind y),\quad g_z(x')=g(x'\ind z),
\end{equation}
where labels specify the order and $w$ is on $ST$. Extend by linearity to rows. Resetting slots means discarding them and inserting independent blanks. No joint instrument with arbitrary prescribed effects is assumed.
\paragraph{N (absence of sectors).}
At a width satisfying N the identity component of the full normalized order automorphism group fixes in the dual only multiples of mass. This group can be larger than the physical controls. Require N at $b_0,2b_0,3b_0,\ldots$ for one fixed positive integer $b_0$. The choice $b_0=1$ is sufficient. Section~\ref{sec:examples} explains why requiring N only at the P widths would lose information.

\paragraph{C (phase test).}
On two cells there are a maximum-length decomposition $m_2=\sum_j f_j$ into positive rows with normalized states $p_i$ satisfying $f_j(p_i)=\delta_{ij}$, and a reversible transformation $U$ with $f_j U=f_j$ for every $j$ and $U^2\ne I$. Maximize length over all such decompositions with codes, before choosing $U$. The rows may be tested separately. A permutation of the rows would change the condition. The exclusion proof needs only a normalized order automorphism with this property.

\paragraph{Wires and physical events.}
For the wire conclusion suppose $X=AB$ with both sites nonscalar. Use the same register and consistency rules on cuts inside cells, allowing arbitrary finite lists and independent permutations of like wires. No growth or symmetry test on an unequal list is needed. For the process conclusions, available events act by positive mass-nonincreasing linear maps, channels preserve mass, and one allows composition, conditioning, discard, randomization and coarse graining. Each implementation of a local event $F$, including a private circuit, has a placement $\widetilde F$ alongside an idle system. On every such cut require both equations
\begin{equation}\label{placement}
 \widetilde F\iota_{\rm in}=\iota_{\rm out}(F\otimes I),
 \qquad \pi_{\rm out}\widetilde F=(F\otimes I)\pi_{\rm in}
\end{equation}
and their counterparts on the other side. Disjoint operations commute and relabelling transports their placements. Implementations agreeing in isolation may have different placements. For a destructive output the second equation gives precisely contraction on the remaining list. We specify \eqref{private} explicitly to avoid assuming that all circuits can be identified by isolated statistics.

\subsection{Plan of proof}
The main contribution of Sections~\ref{sec:storage}--\ref{sec:gradient} is to derive the full normalization differential from G and P. The key is to rule out \emph{each} missing direction. Finding a single symmetry that changes relative normalization would leave this step open.
\begin{center}\small
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\toprule
Conclusion & Decisive inputs and argument\\\midrule
Homogeneity, Sections~\ref{sec:storage}--\ref{sec:hom} & G bounds the number of distinct stationary values of a height on a pure orbit. P converts this into a restriction to quadratic frame coordinates. A repeated binary experiment supplies the mass differential.\\[3pt]
Jordan cones, Section~\ref{sec:hom} & Homogeneity and connected pure transitivity give simple cones on the selected registers. Insertion and discard give all smaller cones by retraction.\\[3pt]
Tensor law, Appendices~\ref{app:composition}--\ref{app:grouping} & N, permutations and private substitution give local swap observables, integer rank constraints and associative generation. C removes the two alternatives with a real square.\\[3pt]
Physical consequences, Section~\ref{sec:process} & Wire permutations open each cell. Product span fixes placements. Directional readout enters only for the corresponding response.\\
\bottomrule
\end{tabular}
\end{center}
Suppose a direction escapes every infinitesimal change of mass. Repeat a distinguishable pair along that direction on independent data blocks. Choose a single padding outcome that is certain on the preparation and exponentially rare on average. It controls the error in differentiating a linear substitution on the register. The missing direction would make the resulting matrices almost the same for every data word. Yet every word demands an appreciable share of one bounded sum of positive operators. The exponential number of words gives the contradiction.
\subsection{Relation to previous results}
The Lie criterion has a direct precedent. In Nakahira \cite[Appendix E, Lemma 54(3)]{Nakahira}, $e_A\circ X_a=a$ and $\exp(tX_a)\in\mathcal A_A$ for every real $t$ say exactly that $m\mathfrak{aut}(C)$ contains every row. His Lemmas 47 and 49--51 obtain both infinitesimal signs using local equivalence, purification and reversible dilation. In his framework local equivalence is equivalent to local tomography \cite[discussion preceding Definition 23]{Nakahira}. We use his determinant argument at the last step. Li \cite[Lemma 2.8, Proposition 3.6, Theorem 3.7 and Proposition 9.5]{Li} obtains normalization directions using recovery on a programmed input and derives transitivity for a group of filters. His Theorems 15.1 and 15.3 study a single nonconstant derivative and a fixed-system cost for actual outcomes, with local equivalence and additional symmetry and coverage hypotheses. Our substitutions are signed endomorphisms. The issue here is why \emph{every} missing direction conflicts with storage.

Ono and Umekawa \cite[Theorem S5.6]{OU} already derive symmetric cones and full measurements before imposing local tomography. They use a retrodiction rule to build order isomorphisms from the dual indexed by interior priors. Their Theorems S5.25 and S5.36 separate tensor identification under local tomography from availability of all channels. Surace \cite[Theorems 1--2 and Proposition 1]{Surace} obtains Jordan geometry from consistent Bayesian reversal or common sources, and selects complex sectors for a locally tomographic pair. We require neither a reversal assignment nor a source realizing every decomposition of a prior. Barnum, Ududec and van de Wetering \cite[Corollary 45]{BUW} supply our passage from homogeneity to a simple Euclidean Jordan algebra. Their steering route to homogeneity requires additional input. Strong symmetry of frames \cite{BH} and connected symmetry of distinguishable ordered pairs \cite{CBS} concern richer orbit hypotheses on a single system. The group in P moves one pure state at a time.

Li's capacity result \cite[Theorem 1]{capacity} uses a calibrated interaction, placement and elementary readout conditions, and a simultaneous return for the communication result. Its guessing task uses a single decoder, with a variant allowing prior assistance. The distinction between equality of isolated channels and equality in a circuit is central also in \cite{survey}. The sender condition in \cite{exchange} protects one output of selected interactions in a pair model. Here substantially stronger assumptions on large lists make the entire physical table injective in the complex case.

For Jordan composites, Barnum, Graydon and Wilce \cite[Definition 4.1 and Theorem 4.15]{BGW} include Jordan generation by products and compatibility of dynamics with adjoints. Our appendices derive generation of the required associative algebras from growth and permutations. They use Li's order retraction and projective dimension argument \cite[Corollary 106.7 and Theorem 108.6]{Li}. Related conditional expectations, permutation characters and integrality tests occur in \cite[Chapters 117--122]{Li} and \cite{Sch}. Li's Lemma 120.1 already gives a factorial penalty for crossed contractions outside a discrete spectrum. His Theorem 122.1 obtains a regular character in an occupied record algebra. Here we obtain a swap observable in the physical Jordan system itself. Private substitution gives a multiplicative trace pairing for that observable. Its nonzero value forces exact rank saturation.

\section{How finite storage restricts the boundary}\label{sec:storage}
Write $K_0$ for the rate bound in G. Repeating an optimal $b$-cell pairwise code on $\lfloor n_j/b\rfloor$ blocks and padding gives $p_b^{\lfloor n_j/b\rfloor}\le K_0^{n_j}$. Read one differing block. Taking roots and limits gives $p_b\le K_0^b$ at \emph{every} width. Conversely a nonconstant row on one cell rescaled to attain zero and one gives two distinguishable states. Repetition gives $2^b$ simultaneous labels. For two nonscalar wires in a cell the same construction on each gives $4^b$.

The same upper bound $K_0^b$ applies to any finite alphabet of states on $b$ cells for which each distinct pair is perfectly separated on \emph{some} finite number of independent copies. For an alphabet of size $l\ge2$ take a common copy count $t$ by padding. Greedily choose strings of length $j$ with minimum Hamming distance $tl(l-1)$, deleting a ball of one smaller radius per choice. This gives at least $l^j/\operatorname{poly}(j)$ strings since the radius is fixed. For any two retained strings at least $t$ positions have the same ordered pair of distinct symbols. Apply that pair's test there. Taking $j$th roots proves the assertion. No common decoder or limit of small error probabilities was used.

Finite-copy discrimination can change when the state cone changes, even on familiar matrix spaces \cite{Arai}. We need a criterion which does not prescribe a tensor cone. For normalized states $x,y$ on the same register, let $x^t,y^t$ denote their independent powers, where $t\ge1$ is an integer. On the entire physical power with mass $m_t$, let $Z_{x^t}$ be the real span of \emph{positive} rows vanishing at $x^t$, and similarly for $y^t$. Use $\ind$ for disjoint products.
\begin{lemma}[Finite separation]\label{zero}
There is an exact separating interval effect at some finite power for $x,y$ if and only if $m_t\in Z_{x^t}+Z_{y^t}$ at some finite power, possibly a different one.
\end{lemma}
\begin{proof}
A separating effect and its complement put the mass in the indicated sum. Conversely, group the $t$ copies supplied by the span condition into a single block. Write $x,y,m$ for the two block states and their mass. Choose $h\in Z_y$ with $m-h\in Z_x$. Each of $m-h$ and $h$ is a difference of two positive rows vanishing at the appropriate state. Add the two rows in each difference and divide both sums by a common $K\ge1$. By compactness we can choose $K$ large enough that the resulting rows $a,b$ satisfy
\[
 0\le a,b\le m/2,\qquad a(x)=b(y)=0,\qquad
 |m-h|\le Ka,\qquad |h|\le Kb .
\]
Absolute values denote two order inequalities. Put $A=m-a$, $R=m-a-b$, $L=K+1$ and $\theta=1-1/K$. Adding the two upper bounds gives $m\le K(a+b)$, so $0\le R\le\theta m$.

We use two groups of blocks. Choose the length $r\ge1$ of the second group first, then the length $j$ of the first, so that
\[
                  4L\theta^r\le1,\qquad j\ge\max\{2L,2Lr\}.
\]
All products below use disjoint slots. Write $m$ also for mass on the indicated slots and fill unused slots with mass. On $s$ slots put $P_s=A^{\ind s}$ and $V_s(a)=\sum_{i=1}^s a_i$. On the first group form
\[
 H_j=\sum_{i=1}^j h_i\!\prod_{k\ne i}A_k,\qquad
 D_j=\sum_{i=1}^j a_i\!\prod_{k\ne i}A_k .
\]
Expanding $(A+a)^{\ind j}$ and keeping the terms with zero or one occurrence of $a$ gives $P_j+D_j\le m$. Also $V_s(a)\le s(m-P_s)$ since $P_s\le A_i$ for each $i$. These are order inequalities on the full physical space, including correlated inputs.

Since $A-La\le h\le A+La$, the sum $H_j$ lies between $jP_j-LD_j$ and $jP_j+LD_j$. In particular $H_j\ge-Lm$. Using $h\ge-Kb$ separately and $j-L\ge j/2$ gives
\[
 H_j\ge-LV_j(b),\qquad
 H_j\le jm-(j-L)(m-P_j)\le jm-\tfrac12 V_j(a).
\]
The second group will let us control both signs of the final test. Set
\[
 T_x=H_j\ind P_r,\qquad
 \ell(a)=V_j(a)\ind m+4L\,m\ind V_r(a).
\]
We claim that
\[
                   4T_x+\ell(a)\le4jm,\qquad 4T_x+\ell(b)\ge0 .
\]
For the upper estimate, the positive row $jm-\tfrac12 V_j(a)$ bounds $H_j$ from above. Using $P_r\le m$ after this substitution, and separately using $H_j\le jm$, gives
\[
 T_x\le jm-\tfrac12 V_j(a)\ind m,\qquad
 T_x\le jm-j\,m\ind(m-P_r).
\]
Add these bounds and double. The claim follows since $2j(m-P_r)\ge4L V_r(a)$.

For the lower estimate split $P_r$ into $R^{\ind r}$ and the difference $P_r-R^{\ind r}$. The first term lies between zero and $\theta^r m$. The second lies between zero and $V_r(b)$ by telescoping one slot at a time using $A-R=b$ and $0\le R\le A\le m$. Use $H_j\ge-LV_j(b)$ on the first term and $H_j\ge-Lm$ on the second. Then
\[
 T_x\ge-L\theta^r V_j(b)\ind m-L\,m\ind V_r(b)\ge-\tfrac14\ell(b).
\]

Interchange $a,b$ and replace $h$ by $m-h$ to define $T_y$. The two pairs of estimates give $-jm\le T_x-T_y\le jm$. Hence
\[
                        f=\frac{jm+T_x-T_y}{2j}
\]
is an interval effect. Since $h(x)=1$ and $h(y)=0$, the values of $(T_x,T_y)$ on the two independent powers are $(j,0)$ and $(0,j)$ respectively. Thus $f$ separates the original states on $t(j+r)$ copies. Only the final interval effect needs to be tested.

\end{proof}
The \hyperref[sec:verification]{verification note} identifies the Lean~4 statement of Lemma~\ref{zero} and the register rules it uses.

At each fixed $t$, failure of $m_t\in Z_{x^t}+Z_{y^t}$ is exactly the existence of a common mass-one vector in the annihilators of the two spans. It need not be a state. The next proof uses only the obstruction at $t=1$.

\subsection{Stationary heights and fixed sets}
Fix a P width $N$. Write $K$ for the effective compact connected transitive group on the pure states at this width, $p$ for a chosen pure state and $M=Kp$. This compact orbit is an embedded real analytic manifold spanning the state space. Use a $K$-invariant Euclidean metric. For $x\in M$ write
\[
 A_x=x+T_x M,\qquad L_x=\R x+T_x M.
\]
The first is the slice of the second at mass one.

\begin{lemma}\label{lem:stationary}
A finite family of pure points with pairwise disjoint affine tangents has size at most $K_0^N$. In particular, this applies if for each pair individually some linear height is stationary at both points with different values.
\end{lemma}
\begin{proof}
We have $L_x=Z_x^\perp$ in the sense of annihilators. Positive rows vanishing at $x$ kill its tangent by minimality. Conversely, the linear row
\[
  a_x(w)=\|x\|^2 m(w)-\langle x,w\rangle
\]
equals half the squared chord distance from $x$ on $M$, since all pure points have the same norm. If a row $h$ kills $L_x$, its value and first derivative on $M$ vanish at $x$. A local graph chart and Taylor expansion give $|h|\le C a_x$ there. Away from that chart use compactness. Hence $C a_x\pm h$ are positive by convexity and vanish at $x$. This proves the equality. Disjoint affine tangents now give $m\in Z_x+Z_y$, so Lemma~\ref{zero} and the alphabet bound apply. A stationary height is constant on the corresponding affine tangent, proving the last assertion.
\end{proof}

\begin{lemma}[Fixed components]\label{lem:fixedcomponent}
Let $S$ be any compact subgroup fixing $p$. The component $Y$ of $p$ in the $S$-fixed set in $M$ is a compact homogeneous orbit under $Z_K(S)^0$. The same disjoint-affine-tangent bound holds on $Y$ and on any equivariant linear projection of $Y$ retaining mass. On each such orbit, writing $D$ for the dimension of its real linear span and $d$ for one plus its manifold dimension, one has
\[
  D\le d(d+1)/2,\qquad
  \sum_i \dim H^i(Y;\R)\le K_0^N
\]
where the cohomology bound uses the orbit under consideration. Moreover any two linear ray tangents meet in a nonzero vector.
\end{lemma}
\begin{proof}
Invariant exponential charts identify the fixed set locally with the fixed tangent space. At a fixed point lift any fixed tangent to a Lie generator and average the generator under $S$. This gives the same tangent from the centralizer Lie algebra, so each connected centralizer orbit is open in the fixed locus. It is closed by compactness, proving the component assertion. If two affine tangents on $M$ at points of $Y$ have a common vector, average the vector over $S$ to obtain a common affine tangent point on $Y$. Also a common affine point maps to one under projection. Thus disjointness on the smaller or projected orbit implies disjointness on $M$, taking any representatives.

Write $Y$ for the orbit in question. A generic linear height has nondegenerate critical points with distinct critical values. Indeed the projection from the normal bundle to the space of height vectors is regular at a normal pair exactly when the critical Hessian is nonsingular, by differentiating the normality equations in a local chart. Apply Sard's theorem. The resulting finitely many critical points continue smoothly under small perturbations with no others by compactness. Gradients of their critical values with respect to the height vector equal the points themselves. Any equalities of different branches can therefore be removed simultaneously since each is locally a hypersurface. A linear height on the affine mass plane extends to an ambient row up to a constant. Different critical values give disjoint affine tangents, so the Betti bound follows by the weak Morse inequalities.

For comparison with the stationarity argument in \cite[Lemma 3.2]{BC}, our ambient representation can be reducible and contains a trivial mass coordinate. We first prove the spanning property that will replace irreducibility. The ranks of $T_xY+T_yY$ and of that sum augmented by $x-y$ attain their respective maxima almost everywhere by analyticity, using invariant volume. If the maxima differed, arbitrarily many independent samples would almost surely have pairwise disjoint affine tangents. Thus almost every pair has a common affine point. Linear ray tangents therefore intersect nontrivially for every pair, by closedness of that rank inequality at fixed individual dimensions. The mass of a nonzero common vector may be zero at an exceptional pair.

These linear intersections span the whole orbit span, even upon omitting any null set of pairs. Indeed, on the open locus where the linear tangent sum has maximum rank, intersections vary continuously. Their span over the remaining full-measure subset thus contains all intersections on that open locus. The span on that locus is invariant under the transitive group. Orthogonally project away from it in an invariant metric. Some orbit point plus a tangent has zero projection, by common affine intersection at a generic pair. But the projected point and projected tangent are orthogonal by constancy of the projected orbit norm. The orbit projects to zero by transitivity. This proves spanning.

Write $h_i$ for the maximum dimension of a sum of $i$ linear ray tangents, $h_0=0$. Generic tuples attain the maxima by analytic minors. The increments $c_i=h_i-h_{i-1}$ weakly decrease by inclusion. If $c_i=c_{i+1}>0$, fix a generic tuple of length $i-1$ with tangent sum $U$. For almost all further $x,y$ all relevant dimensions are generic by Fubini, giving
\[
 \dim(L_x\cap U)=d-c_i=d-c_{i+1}=\dim(L_x\cap(U+L_y)).
\]
Thus $L_x\cap L_y\subseteq U$ almost everywhere, contradicting the spanning assertion since $c_i>0$. Summing the strictly decreasing positive increments starting with $d$ proves the dimension estimate.
\end{proof}

\subsection{The stabilizer rank and every large factor}
Write $H_p$ for the stabilizer in $K$ of the seed $p$. The notation includes disconnected stabilizers. Rank means dimension of a maximal torus.

\begin{lemma}\label{lem:rankgap}
Put $L=N\log_2 K_0$. Then $\operatorname{rank} K-\operatorname{rank} H_p\le L$. For any subproduct $J$ of simple factors on the finite covering product of $K$, one has
\[
 \dim \operatorname{span}_{\R}(Jp)
       \le C\bigl(1+\dim J+L^2\bigr)^2
\]
with $C$ universal.
\end{lemma}
\begin{proof}
Take a maximal torus $S$ of $H_p$ and put $Z=Z_K(S)^0$. The identity component of $Z\cap H_p$ is $S$, since a larger connected compact centralizer in $H_p$ would enlarge that torus. The fixed component in Lemma~\ref{lem:fixedcomponent} is therefore a quotient of the compact connected group $Z/S$ by a finite group of right translations. All these translations are homotopic to identity. By finite-cover transfer its real cohomology is that of $Z/S$. We use the standard cohomology theorem for compact connected Lie groups: the real cohomology is exterior on as many odd generators as the rank (see \cite[Theorem 3.6]{Fok}). Since $Z$ contains a maximal torus of $K$ extending $S$, the total Betti number here is $2^{\operatorname{rank}K-\operatorname{rank}H_p}$. Lemma~\ref{lem:fixedcomponent} gives the rank gap.

Pass to the finite covering product of a torus and simply connected compact simple factors. Ranks and Lie algebras are unchanged. In a maximal torus extending $S$, take the identity component $S'$ of its complementary torus to $J$ intersected with $S$. Its codimension inside that complementary torus is at most $L$. The $S'$-fixed component through $p$ contains $Jp$. Its centralizer has effective dimension at most $\dim J+O((1+L)^2)$. Indeed $S'$ acts trivially, and the complementary roots vanishing on $S'$ lie in an annihilator of dimension at most $L$. They form a reduced crystallographic root system with $O((1+L)^2)$ roots by the classical and exceptional root counts. Apply the dimension bound of Lemma~\ref{lem:fixedcomponent} to this component.
\end{proof}

The central torus of $K$ itself has rank at most $L$. Indeed its independent weights span the dual of its Lie algebra by effectivity. For a basis chosen among these weights, each projection of $p$ to the corresponding complex weight space is nonzero and has constant norm under $K$, by centrality and spanning. The real part of the pairing with that projected seed, divided by its squared norm, is bounded by one on the pure orbit and reads the cosine of the corresponding central phase. The map to the product of the weight circles is surjective by its differential. Thus all central sign choices give pairwise distinguishable states by shifting and halving the corresponding readings. Apply G at width $N$.

\begin{lemma}[Individual degree]\label{lem:individualdegree}
For all sufficiently large $N$, each simple factor of rank $r>N^2$ acts on every irreducible complex constituent in tensor degree at most four in its defining representation and dual.
\end{lemma}
\begin{proof}
Fix that factor $J$ alone. Every $J$-type occurring in the ambient complexification occurs in the complexification of $\operatorname{span}_{\R}(Jp)$. Indeed the projection of $p$ to any nonzero $J$-isotypic summand is nonzero by $K$-invariance of that summand and cyclicity of $p$. Its $J$-orbit spans at least one copy of the type. Lemma~\ref{lem:rankgap} therefore bounds the irreducible dimension by $O(r^4)$, regardless of the ranks of all other factors.

Here are details of the weight estimate. At large rank only classical types occur. In A with $n=r+1$, if every coordinate multiplicity in a highest weight were at most $n-5$, its Weyl orbit would have at least $\binom n5$ members. Indeed the factorial product under that cap is maximized by transferring units to the larger parts until the multiplicities are $n-5,5$. Subtract the modal coordinate, leaving at most four nonzero integer entries. In B,C,D support size $j$ from $5$ to $r-5$ gives at least $\binom rj$ permutations, and larger support gives at least $2^{j-1}$ signs. Thus at most four entries survive there too, integral since there are zeros. The possible last sign in D is immaterial.

For each positive outer entry $a$ in dominant coordinates multiply the Weyl dimension factors for roots $e_i-e_j$ against the middle zero block. Do the same from that block to each negative outer entry. Each product is bounded below by a constant times $r^{\min(|a|,5)}$, replacing $|a|$ by its truncation at five in $1+|a|/(j-i)$ and cancelling factorials. These root sets are disjoint and omitted factors are at least one. Thus total absolute weight is at most four eventually. Products of highest exterior vectors and, in type A, their duals realize the constituent in that degree. We use the standard highest-weight and Weyl dimension formulas as in \cite[Lectures 14--20 and Corollary 24.6]{FH}.
\end{proof}

\section{Why only quadratic terms can survive}\label{sec:compact}
\subsection{A stabilizer on all but linearly many axes}
Fix $R=N^2$ and take $N$ sufficiently large throughout. All bounds are uniform in the factors at that width. The individual degree bound gives more information when paired with the rank gap. Call a simple factor of rank above $R$ large. The defining axes below refer to the classical representation, regardless of the physical wires.

\begin{lemma}\label{lem:sparseframes}
For each large factor one can choose defining coordinates so that the standard classical subgroup on the complement of a coordinate space of dimension $O(N)$ fixes the seed $p$. The conclusions hold simultaneously for the same $p$.
\end{lemma}
\begin{proof}
Choose one maximal torus of $K$ containing a maximal torus of the stabilizer. Work on the finite covering product of simple factors and a torus. Write $L=N\log_2 K_0$. Every weight occupied by $p$ annihilates the stabilizer torus, so all these weights span a space of dimension at most $L$. Restrict to one large classical factor. Each restricted weight has a representative supported on at most four torus axes by the individual degree bound. In special unitary type representatives are taken modulo the constant vector. Choose a basis from these weights and remove all axes in their chosen supports, at most $4L$ in total. The full standard torus on the remaining good axes fixes $p$. In special unitary type this torus has the trace-zero constraint.

On the good axes consider roots $e_a-e_b$ in type A, and $e_a\pm e_b$ otherwise. Mark a pair active if at least one corresponding root $\mathrm{SU}(2)$ moves $p$. Choose a maximal collection of disjoint active pairs and one active root per pair. Write $k$ for its size. Their compact rank-one groups commute. Let $T'$ be the connected part of the subtorus of the good torus annihilated by all chosen roots. On a selected pair the two torus coordinates are equal or opposite. Each such pair still has a free parameter, as does each unused good axis, subject only to total trace zero in A.

The only roots of the factor vanishing on $T'$ are the chosen roots, their negatives, and roots entirely on removed axes. Indeed, apart from the trace condition, each pair and each unused coordinate varies independently. In type A a vector in the annihilator on the good axes is a combination of the chosen differences plus a constant. A root has support at most two, so some untouched pair or singleton forces the constant to vanish. This also excludes roots involving one good and one removed axis. In types B and C the single-coordinate and doubled roots on good axes do not vanish. Thus the Lie centralizer is the sum of the chosen rank-one algebras and an algebra commuting with them. All points obtained by their product group $P$ from $p$ are fixed by $T'$. If a test vector is also $T'$-fixed, then testing stationarity there needs only the Lie centralizer, by averaging any tested generator over $T'$.

Use an invariant Hermitian metric and decompose the complexified space into isotypic summands for the product of the chosen $\mathrm{SU}(2)$ groups. Each projection of $p$ onto an occupied summand is a product of zero-weight unit vectors and one vector in the multiplicity space. Indeed $p$ is fixed by the chosen root tori, and an irreducible rank-one representation has a zero weight only at integer spin, with multiplicity one. Write $(\ell_i)$ for the spins. Restriction of a defining or dual slot of the classical group gives a sum of trivial modules and doublets for individual selected groups. Hence $\sum_i\ell_i\le2$ by degree at most four, as each doublet contributes at most spin $1/2$.

Use the real part of the Hermitian pairing with this single projection of $p$ as a height. The test vector is fixed by $T'$ since the isotypic projection commutes with $T'$. The height on $Pp$ is a positive constant times the product of the zonal coefficients
\[
 1,\qquad \cos\theta,\qquad (3\cos^2\theta-1)/2
\]
for spins zero, one and two. Here $\theta$ is the angle of the rotated north pole to its original axis. These formulas are the ordinary vector and traceless symmetric square representations of three-dimensional rotations, using respectively $z$ and $zz^{\mathsf T}-I/3$ at the pole $z$. Generators in the commuting algebra give zero derivatives at all these points: they act skew-Hermitianly on the multiplicity vector, and every zonal coefficient is real. For spin one the two polar choices $z,-z$ are stationary under all rotations. For spin two the choices $z$ and an orthogonal axis are stationary. Together with the centralizer argument this proves stationarity on the full pure orbit whenever the active axes of the selected height have the stated positions.

Greedily choose occupied spin patterns covering the $k$ groups, each bringing at least one new group, until all have been covered. Activity ensures each group is covered. Each pattern covers at most two groups. At each step retain one new group and choose for it a flip from the pole to the opposite pole if its spin in this pattern is one, or to a perpendicular axis if its spin is two. Later chosen groups act trivially on the present pattern. Form the $2^b$ points given by independent choices of the $b$ retained flips. At the first differing step of two words, undo earlier common rotations in the reading. Use the corresponding pattern height above. All other axes relevant to that height are now at their poles. Both points are stationary, with distinct values in ratio $-1$ or $-1/2$. They are therefore distinguishable at some finite copy number. The finite-copy alphabet bound gives $b\le L$, so $k\le2L$.

Remove the endpoints of the chosen pairs. Outside the at most $8L$ removed torus axes no remaining two-coordinate root group moves $p$, by maximality. These groups generate the full standard smaller group in A and D. In C brackets of roots $e_a-e_b$ and $e_a+e_b$ yield the doubled roots as well. In B retain the even-dimensional orthogonal subgroup and put the single unpaired real coordinate among the exceptions. The defining exceptional dimension is thus $O(1+N)$ in every type. All these choices are made within separate commuting factors fixing the original seed.
\end{proof}
\subsection{A bound on the joint degree}
Work at a pure-transitive width $N$ with connected compact group $K$ and seed $p$. Call a simple factor large if its rank exceeds the chosen threshold, at least $N^2$. Write $U_j$ for its complex defining module, allowing dual slots in type A. The preceding results give each large factor an exceptional coordinate space $E_j$ of dimension $O(N)$ outside which the full standard subgroup fixes $p$. Use matching pairs of complex coordinates in symplectic type. We have bounded each individual defining tensor degree by four.

\begin{lemma}\label{lem:jointdegree}
On each complex irreducible constituent the \emph{sum} of the defining tensor degrees over the large factors is at most two.
\end{lemma}
\begin{proof}
Write $d_j$ for the minimal number of slots required at the $j$th large factor and $d=\sum_j d_j$. Choose its embedding in the prescribed slots by the highest exterior vectors used in Lemma~\ref{lem:individualdegree}, with a module $W$ for the remaining factors. One may treat each copy separately. Pass to the quotient by the sum of the images of inserting an invariant pair into any two slots of one large factor. These are the standard bilinear-form tensors, or a defining and dual pairing in type A. The constituent embeds in this quotient. Indeed orthogonal projection of each such image onto the constituent is zero by minimality of the individual degree.

The projected seed has a representative supported in $E_j$ or its coordinate dual in every large slot. Split each slot into exceptional and complementary coordinates. By the first fundamental theorem for classical groups \cite{Goodman}, complementary-slot invariants are sums of complete pairings. There are too few slots to use a determinant tensor for the special orthogonal or special unitary group. For clarity, on fewer slots than the complementary dimension the orthogonal reflection can be matched on each tested real tuple by a rotation, and a unitary matrix can similarly be matched by a special unitary one by correcting the unused determinant. Multilinearity (using conjugate coordinates for dual slots) thus gives the full orthogonal and unitary invariant descriptions. Quaternionic unitary invariants in complex defining coordinates are the symplectic pairings. Apply the theorem successively at the large factors. In the quotient, each complementary pairing equals minus its exceptional part. This proves the representation claim, allowing arbitrary coefficient tensors in $W$.

Enlarge each $E_j$ by a bounded number of coordinates if necessary so that it can contain flags for the degree-$d_j$ representation. Keep enough spare coordinates to choose a disjoint matching copy $F_j$ of $E_j$ and another copy of $L_j=E_j\oplus F_j$. Use whole symplectic coordinate pairs. Rotate all $E_j$ to $F_j$ simultaneously and call the resulting pure point $q$. At $p$ every term in a representative of a projected cone tangent has at least $d-1$ slots in the corresponding $E_j$ spaces. Differentiation of a tensor action changes at most one slot at a time, and the radial vector changes none. At $q$ the corresponding statement holds with $F_j$.

To justify this comparison modulo inserted pairs, map the defining space to $L_j$ by identity on $L_j$, $i$ times the matching identification on its spare copy and zero elsewhere. Use the same prescription on dual coordinates in type A, with the same coefficient $i$. The tensor product of these maps kills every inserted pairing by $1+i^2=0$. Before applying them we may act by any common compact rotation in all slots of a factor, with the usual dual action in dual slots. This again kills all inserted pairings.

For rotations near identity the two images of $E_j$ and $F_j$ in each slot remain complementary. The resulting image of a common tangent class has at least $d-1$ slots of each kind. If $d\ge3$ this is impossible for a nonzero tensor by expanding the direct sums of the slots. The image is zero for all rotations by analyticity. Precomposition by any rotation merely permutes this family of maps. The common kernel over all rotations on the constituent is invariant under all factors, including those acting on $W$. It is proper. In the highest-wedge realization take flags supported in $L_j$, using disjoint defining and dual coordinate flags in type A and totally isotropic flags in orthogonal or symplectic type. These highest tensors survive the unrotated map. Complex irreducibility therefore forces the kernel to vanish.

Finally, take the real equivariant projection into the complex constituent, viewed as a real representation, retaining mass separately. The non-mass part of the projected orbit has constant positive norm by spanning and transitivity. A cone tangent of mass $a$ has non-mass component equal to $a$ times that orbit point plus an orthogonal vector. Thus vanishing of the common tensor class forces the whole common cone tangent to vanish. Yet generic mass-one intersection passes by differentiation to this projected orbit, and nonzero cone-tangent intersection extends to every pair by continuity. The contradiction proves $d\le2$.
\end{proof}

\subsection{Counting factors and coefficient functions}
Choose irreducible summands successively, each containing one previously unseen large factor, and mark all large factors covered by each choice. On the chosen summand take a real row in a nonzero torus-weight plane for the new factor, with a sign-changing element in that factor. Concretely take the real part after projecting to the complex weight space and pairing with a covector, choosing a phase so the row is nonzero. Its positive maximum exists by spanning and sign symmetry. Normalize to maximum one and rotate a maximizer to $p$, conjugating the sign change within its factor. Later selected factors leave the earlier rows unchanged. The $2^b$ products of these independent flips for $b$ steps are pairwise distinguishable. At the first differing step undo the common earlier flips in that row, then shift by mass and halve. The capacity bound gives $b\le N\log_2 K_0$. Each step covers at most two large factors by Lemma~\ref{lem:jointdegree}, so there are at most $2N\log_2 K_0$ large factors.

With the same $R=N^2$, let $l$ count the remaining simple factors. Include the central torus in the remaining group. The central torus has rank at most $N\log_2 K_0$ by the independent central-weight signs. The product of the standard complementary subgroups of all large factors fixes $p$. Its fixed component contains the entire remaining orbit of $p$. Its centralizer has dimension at most $C(N^3+l R^2)$, since each large factor contributes only rotations on its $O(N)$ exceptional axes and at most one scalar direction on the irreducible complement. The tangent-span estimate on the fixed component thus bounds the span dimension $D$ of the remaining orbit by $C'(1+N^3+l R^2)^2$.

Each complex constituent has at most $\log_2 D$ active remaining simple factors. Indeed the projection of $p$ to that constituent is nonzero, and contracting the large slots by a suitable row leaves a nonzero vector of the remaining irreducible. Its orbit spans that irreducible, whose dimension is at least two per active factor, multiplied over the factors. Repeating the preceding sign count for unseen remaining factors gives
\[
 l\le N\log_2(K_0)\log_2 D
 \le C''N\bigl(1+\log N+\log R+\log(1+l)\bigr).
\]
Consequently $l=O(N^2)$ and $D\le\operatorname{poly}(N)R^4$. In particular $D=O(N^{12})$ with our threshold. Indeed the displayed bound on $l$ first gives $O(N\log N)$ by absorbing the logarithm when $l>N^2$, or the stated $O(N^2)$ otherwise, and the bound on $D$ then follows. All linear coefficient functions of the remaining orbit are restrictions of rows to that span and lie in one left-translation-invariant space of dimension at most $D$. In fact $y\mapsto f(yp)$ goes to $y\mapsto(f\circ h^{-1})(yp)$ under left translation by $h$. We make no such assertion about right translations.

\section{The mass differential on every fixed register}
\label{sec:gradient}

Fix a register of $b$ cells, with mass $m$ and normalized base $\Omega$. Write
\[
 h(T)=\max\{ |fTx|: x\in\Omega,\ 0\le f\le m,\ fx=0\}
\]
for an arbitrary real linear endomorphism $T$ of the register. Here the absolute value matters. The maps below are mathematical linear maps. No implementation, positivity or even approximate positivity on the entire cone will be required.

\begin{theorem}\label{th:grad}
Under the register rules, G and P, for any two perfectly distinguishable normalized states $x_1,x_0$ of this fixed register, no finite constant $C$ satisfies
\[
 |mT(x_1-x_0)|\le C h(T)\qquad\text{for all linear }T.
\]
\end{theorem}

Here is the idea of the proof. We use many independent copies of the two letters, with a fixed auxiliary preparation giving certainty to an exceptionally rare reading on the remaining cells. The rarity controls variations of the reading in directions transverse to the group orbit. If the proposed bound held, the variation would be almost the same on all words. On the other hand, at a word where a label is certain, its variation has substantial overlap with a positive matrix specific to that label. These matrices have bounded sum after a polynomial rescaling, contradicting the exponential number of words.

\subsection{Linear substitutions on the orbit span}

Let $N$ range over the unbounded P widths. For each sufficiently large $N$, write a point of the pure orbit $Kp$ as $(y,Z)$, allowing multiple parameters for one point. The low factors, including the central torus, give $y$ in a compact group. For each large factor $i$, $Z_i$ is an orthonormal $k_i$-frame in $\mathbb F_i^{n_i}$, with $\mathbb F_i=\mathbb R,\mathbb C$ or $\mathbb H$. Here $k_i\ge1$ counts columns over the given field, enlarging an empty exceptional space by a line if needed. Each symplectic pair counts as one quaternionic column. Use right scalar multiplication on columns and field-linear matrices on the left. Each $n_i\ge 2k_i+2$ and $k=\sum_i k_i$ is polynomially bounded in $N$. In fact $k=O(N^2)$, since each of $O(N)$ factors contributes $O(N)$ columns. A parameter $(y,Z)$ represents $gyp$, where $g$ is the product of compact rotations completing the selected columns. The orthogonal action descends from the spin cover because it uses only defining tensor slots. Two completions differ on the right by a complementary rotation fixing $p$ and commuting with $y$. No global choice of a continuous completion is needed. The product cover makes all frame choices independently possible. Unused columns allow determinant corrections in the special orthogonal and special unitary groups. Expectations over $Z$ use independent uniform frames. If there are no large factors, the low orbit span alone would have polynomial dimension, impossible since independent binary labels give exponentially many linearly independent states. Thus $k\ge1$.

For any row $F$ on $E_N$ use the expression
\[
 F(y,Z)=\mu(y)+\ell_y(Z)+q_y(Z)
\]
given by the terms of total degrees zero, one and two in the large factors. The linear and homogeneous quadratic polynomials here are over the reals. Two details about this expression are essential.
\begin{enumerate}
\item The quadratic part has zero left Haar mean $\int q_y(gT)\,dg=0$ for \emph{every} tuple $T$ of column matrices, including off the frames. Thus $\mu(y)$ is the frame mean.
\item For every tuple $A$ of square field-linear matrices the rule
\begin{equation}\label{eq:centered}
 F\bigl(\mathcal L_A(y,Z)\bigr)=
 \mu(y)+\ell_y(AZ)+q_y(AZ)-\mathbb E_{Z'}q_y(AZ')
\end{equation}
is induced by one real linear map $\mathcal L_A$ on $E_N$, with $\mathcal L_I=I$. Its dependence on $A$ has degree at most two.
\end{enumerate}

To verify both assertions, work in the complexified isotypic decomposition for the large factors. In degree two use the defining slots, using the conjugate slot for a dual of a unitary defining representation. For singular $A$ also, use conjugation in that slot. In symplectic type use the complex realization of quaternionic matrices. In mixed blocks the action is the external tensor product, with no invariant. For a single large group the squares of defining slots split into symmetric and alternating parts. Remove the metric in the orthogonal symmetric square, the alternating pair in the symplectic exterior square, or the identity in a unitary defining times conjugate pair. These standard decompositions follow from the highest weights and dimensions \cite{FH}. In like slots impose the appropriate symmetric or alternating symmetry. Let $P$ project orthogonally off the invariant pair in the resulting tensor space, or be the identity if there is none. These are precisely the traceless realizations of the degree-two irreducibles at the ranks under consideration. Let $R$ denote the action in the two slots before $P$, extended to field-linear matrices. It respects the slot symmetry. The small support conclusion says that the seed at $y$ is $P W_y$ for a tensor $W_y$ supported on the chosen small coordinates, with multiplicity spaces understood. In particular a complementary invariant sum, when present, can be replaced by minus the corresponding small sum modulo the full invariant. In symplectic type the small coordinates comprise entire quaternionic lines. One can choose $W_y$ linearly in the projected $yp$ by fixing a right inverse from the image of the supported tensors under $P$ to those tensors. This allows arbitrary multiplicities.

Pair with a row $H=HP$ and take the real part. The polynomial $q_y(Z)$ comes from $H R(g)W_y$ for $Z$ the selected columns of $g$. Its value on arbitrary column matrices is defined by the very same slot formula, which gives the claimed vanishing left mean, since $H$ kills invariants. For a frame,
\[
 H R(A)R(g)W_y-\int H R(A)R(g')W_y\,dg'
   =H P R(A)P R(g)P W_y .
\]
Indeed $\int R(g')\,dg'=I-P$, and $P$ commutes with $R(g)$. This identity proves that the centered substitution acts by $P R(A)P$ tensored with identity on the multiplicities. Degree-one substitutions are direct and degree zero is fixed. Restrict the direct sum of these maps to real inputs and project by $v\mapsto(v+\bar v)/2$ for the original real structure. Evaluation by any complexified real row then gives \eqref{eq:centered}. It would be wrong to choose arbitrary representatives agreeing on frames. For instance $\|Z_1\|^2-\|Z_2\|^2$ for two columns vanishes on frames, yet a projection onto the first of two coordinate lines can change it to one even after subtracting its transformed frame mean. Such a term violates the off-frame mean condition.

All functions of $y$ obtained by testing fixed frames, taking frame averages or conditioning these averages on some columns belong to one left-translation-invariant real function space of dimension $D=O(N^{12})$. Use the restrictions $y\mapsto f(yp)$ with fixed seed, which include constants by mass. Fixing the frames just replaces $f$ by $f\circ g$. Integration stays in this space. All matrix coefficients with variable seed would instead cost up to $D^2$. For a nonnegative function $g$ in this space,
\begin{equation}\label{eq:low}
 \max g\le D\int g(y)\,dy .
\end{equation}
With normalized Haar measure the sum of squares of an orthonormal basis is constant by translation invariance, hence equals $D$. Apply Cauchy--Schwarz and $\int g^2\le(\max g)\int g$.

\subsection{One column at a time}

Fix $y$ and an interval row $F$, suppressing $y$ for now. In a given block write $n=n_i$, $d=k_i$. For a unit vector $v$ let $q_r(v)$ be the quadratic part evaluated with only column $r$ of this block nonzero, equal to $v$. Denote by $u_r(v)$ the average of $q_r(v\alpha)$ over unit field scalars $\alpha$, and put $U(v)=\sum_{r=1}^d u_r(v)$. Each $q_r$ has sphere mean zero by off-frame centering. These statements hold in every right-rotated orthonormal column basis since a right rotation preserves uniform frame measure and commutes with the left action.

Give column $r$ the value $v\alpha$ for a uniform unit scalar, complete by a uniform frame in its field-orthogonal complement, and take all other blocks uniform. The conditional mean of $F$ is
\begin{equation}\label{eq:onecolumn}
 \mu+u_r(v)-\frac{U(v)-u_r(v)}{n-1}.
\end{equation}
All mixed and linear terms average to zero by column signs. The mean of a real quadratic form on a real unit sphere is its trace divided by real dimension. The field line of $v$ has real dimension $e=\dim_{\mathbb R}\mathbb F_i$, so removing it from the entire sphere gives exactly the last term. If only the two signs of $v$ are used in column $r$, the second term changes to $q_r(v)$ and the last term stays unchanged.

Summing \eqref{eq:onecolumn} over $r$ and using nonnegativity yields
\[
 U(v)\ge -\frac{d(n-1)}{n-d}\mu .
\]
Inserting this in each individual inequality gives $u_r(v)\ge-(n-1)\mu/(n-d)$. Applying the sign-only version with these bounds on the other $u_s$ gives
\begin{equation}\label{eq:relative}
 q_r(v)\ge-\frac{n-1}{n-d}\mu\ge-2\mu .
\end{equation}
The dependence on $\mu$ is important even when the frame dimensions grow slowly.

Average \eqref{eq:onecolumn} over $r$ within each block. This gives a field-Hermitian form on unit vectors $v^* E_{F,i}(y)v$, with
\[
 v^* E_{F,i}(y)v=\mu+\frac{n-d}{d(n-1)}U(v),\qquad
 0\le E_{F,i}(y)\le I .
\]
Indeed each phase-averaged real quadratic form has self-adjoint real matrix commuting with every right unit scalar, hence a field-Hermitian matrix. This also follows by tracing on the field line using the phases $1,\mathrm i,\mathrm j,\mathrm k$ in quaternionic type. The quantity $U(v)$ is the real trace of $q$ on matrices supported on this field line in this block alone, divided by $e$. Thus it is independent of the chosen column basis. Use $E_F(y)$ for the tuple of these matrices. The construction is linear in the row. In particular $\sum_j E_{F_j}(y)\le I$ whenever $F_j\ge0$ and $\sum_j F_j\le m_N$.

\subsection{Extension to contractions and the derivative at zero}

Let $T_i$ be arbitrary field contractions of the frame shapes. Change column coordinates to make each block have columns $t_r v_r$ with $(v_r)$ orthonormal and $0\le t_r\le1$. This is possible by diagonalizing $T_i^* T_i$ and choosing orthonormal completions for the zero columns. In each block choose a uniform orthonormal family $(w_r)$ in the complement of all its $v_r$. The columns
\[
 t_r v_r+\sqrt{1-t_r^2}\,w_r
\]
give a frame. Its average reading equals $F(T)+\sum_r(1-t_r^2)b_r$, summing over all blocks, with $b_r=\mathbb E q_r(w_r)$. Here $F(T)=\mu+\ell(T)+q(T)$ denotes the polynomial extension. By \eqref{eq:relative}, $b_r\ge-2\mu$. The sphere mean is zero and the removed $d$ field lines each have mean at least $-2\mu$, so $b_r\le2d\mu/(n-d)\le2\mu$. Thus
\[
 -2k\mu\le F(T)\le1+2k\mu .
\]
Assume now $\mu\le\epsilon$, put $\delta=(2k+1)\epsilon$, and take $0<\delta\le1$. Testing $T,-T$ and then $\pm\sqrt\delta\, T$ gives
\begin{equation}\label{eq:contractionbounds}
 -\delta\le q(T)\le1+\delta,\qquad |\ell(T)|\le 3\sqrt\delta.
\end{equation}
For square field contractions $A_i$ put $B_i=(I-A_iA_i^*)^{1/2}$. The real second moments of $AZ$ and $BZ$ add to those of $Z$ by column signs and isotropy. Hence the means of $q(AZ)$ and $q(BZ)$ sum to zero. Each is at least $-\delta$ by \eqref{eq:contractionbounds}, so
\begin{equation}\label{eq:centeringmean}
 |\mathbb E q(AZ)|\le\delta .
\end{equation}

For a tuple of field-Hermitian $R_i$ with $\|R\|=\max_i\|R_i\|_{\rm op}\le1$, set
\[
 \mathcal D_R=\left.\frac{d}{dt}\right|_{t=0}\mathcal L_{I+tR}.
\]
When $\sup_y \mu(y)\le\epsilon$, the polynomial $P(t)=F(\mathcal L_{I+tR}z)$ for any normalized $z$ has degree at most two and satisfies
\[
 -6\sqrt\delta-8\delta\ \le\ P(t)\ \le\ 4+6\sqrt\delta+9\delta
 \qquad (|t|\le1).
\]
For a pure $z$ apply \eqref{eq:contractionbounds} and \eqref{eq:centeringmean} with $(I+tR)/2$, then rescale the degrees. Convexity gives the result on mixed states. When $P(0)=0$, the quadratic coefficient has absolute value at most $19$ by averaging the two endpoint values. When $F(z)=0$, testing both signs of $t=\delta^{1/4}$ therefore gives
\begin{equation}\label{eq:forbidden}
 |F\mathcal D_R z|\le33\delta^{1/4}.
\end{equation}
The constants here are independent of the register dimensions and the particular row.

\subsection{Detecting a label at a maximum}

Assume the preceding uniform mean bound with $\delta$ decreasing exponentially in $N$, while $k,D$ grow at most polynomially. In what follows take $\delta\le 1/(4096k^4)$. For a pure point $(y,Z)$ with $F(y,Z)=1$ define a tuple of field-Hermitian matrices $\Gamma$ by
\[
 \langle\Gamma,R\rangle=\tfrac12\ell_y(RZ)+q_y[Z,RZ].
\]
Here $q[\ ,\ ]$ is the symmetric real polarization, and the matrix pairing sums real parts of field traces of products over all blocks. Its dual norm for the maximum operator norm on $R$ is $\|\Gamma\|_1$, the sum of absolute values of field eigenvalues, by diagonalization and testing the sign. Throughout this subsection estimates hold for every choice of parameters realizing the pure point. By \eqref{eq:centeringmean} the correction in \eqref{eq:centered} has derivative of order $O(\delta)$, uniformly in $\|R\|\le1$, by differencing the quadratic at $t=\pm1$. Its values there are bounded by $4\delta$ after rescaling, so the error in the half derivative is at most $2\delta$. Thus
\begin{equation}\label{eq:gradmass}
 \tfrac12 F\mathcal D_R(y,Z)=\langle\Gamma,R\rangle+O(\delta),
 \qquad \langle\Gamma,I\rangle=1+O(\sqrt\delta).
\end{equation}
The second assertion uses $\langle\Gamma,I\rangle=1-\mu-\ell(Z)/2$.

Each $\Gamma_i$ is supported on the column space of $Z_i$. Indeed a Hermitian $R_i$ supported on the orthogonal complement kills $Z_i$. An off-diagonal Hermitian $R_i$ between the two spaces acts on $Z_i$ just as a skew-Hermitian matrix does, giving a tangent to a curve of frames. Stationarity at the maximum kills this derivative of the original polynomial. The resulting rank sum is at most $k$. Moreover for any tuple of field-orthogonal projections $P$ the contraction bounds give
\[
 1+2k\mu\ \ge\ F((I-P)Z)
   =1-2\langle\Gamma,P\rangle+q(PZ)
   \ \ge\ 1-2\langle\Gamma,P\rangle-\delta .
\]
Testing the negative spectral projection shows that the sum of the absolute negative eigenvalues is at most $\delta$. Thus $\|\Gamma\|_1\le2$ for large $N$ and some eigenvalue $\lambda\ge1/(2k)$ occurs in a block $i$. Choose a unit eigenvector $v$ there, and let $P_v$ project onto its field line and be zero in the other blocks.

Use the Euclidean norm of the entries, $\|T\|_{\rm F}^2=\sum_i\operatorname{Re}\Tr_{\mathbb F_i}(T_i^*T_i)$, with each quaternionic entry counted once. Define
\[
 Q(T)=q(T)+\delta\|T\|_{\rm F}^2 .
\]
This is a positive semidefinite real quadratic form, since Frobenius unit vectors are contractions. We have $Q(Z)\le2$ for large $N$, $\|P_vZ\|_{\rm F}=1$, and
\[
 Q[Z,P_vZ]=\lambda-\ell(P_vZ)/2+\delta\ge\lambda/2.
\]
Hence $Q(P_vZ)\ge\lambda^2/8$ by Cauchy--Schwarz. The real trace of $Q$ on matrices supported on the field line of $v$ in the given block is at least this much, since $P_vZ$ is a unit vector there. The subspace has real dimension $ed$ in the notation of \eqref{eq:onecolumn}. Consequently
\[
 U(v)\ge\frac{\lambda^2}{8e}-d\delta,\qquad
 v^* E_{F,i}(y)v\ge\frac{1}{512 k^3}
\]
for all sufficiently large $N$. For the last inequality use $(n-d)/(n-1)\ge1/2$, $e\le4$, $d\le k$ and exponential smallness of $\delta$.

We need one positive matrix per label, valid simultaneously for every realization. Put
\[
 L_F=D\int E_F(y)\,dy,\qquad
 \Lambda_F=I-(I+L_F)^{-1}.
\]
Equation \eqref{eq:low} on every quadratic form gives $L_F\ge E_F(y)$ for every $y$. Inversion reverses order on positive definite matrices by congruence, also over the quaternions. Spectral calculus on $[0,1]$ then gives
\[
 0\le\Lambda_F\le I,\qquad
 \Lambda_F\ge\tfrac12 E_F(y),\qquad \Lambda_F\le L_F.
\]
In particular $\sum_j\Lambda_{F_j}\le D I$ whenever $F_j\ge0$ and $\sum_j F_j\le m_N$. These are exact inequalities. At every maximizing point the chosen positive eigenvector of $\Gamma$ contributes at least $1/(2048 k^4)$ to the pairing with $\Lambda_F$, and the negative eigenvalues cost at most $\delta$. Hence
\begin{equation}\label{eq:overlap}
 \langle\Gamma,\Lambda_F\rangle\ge\frac{1}{4096 k^4}
\end{equation}
for large $N$, uniformly over all the indicated interval rows and all maximizing points.

\subsection{The repeated binary experiment}

\begin{proof}[Proof of Theorem~\ref{th:grad}]
Suppose the stated inequality holds for one perfectly distinguishable pair, with a fixed $C$. Use $s=\lfloor N/(2b)\rfloor$ independent $b$-cell slots as data. The remaining $a=N-bs\ge N/2$ cells serve as padding. Choose on each padding cell two distinguishable letters and a distinguishing binary test. The $2^a$ product rows on the padding, extended by mass on the data, sum to $m_N$. Each row is certain on its associated independent preparation. Their means over $y,Z$ sum to one. Select one row $E$ with mean at most $2^{-a}$ and keep its associated padding preparation fixed thereafter. By \eqref{eq:low} the frame mean for $E$ is bounded uniformly in $y$ by $\epsilon=D2^{-a}$. The same holds for every row $0\le F\le E$. Thus $\delta=(2k+1)\epsilon$ is exponentially small for all the needed estimates.

For each word $j$ of length $s$ in the letters $x_0,x_1$ let $z_j$ be the independent preparation of that word and the fixed padding. Let $F_j$ be the product of its distinguishing data row and the chosen padding row. We have
\[
 \sum_j F_j=E,\qquad F_j(z_j)=E(z_j)=1.
\]
These statements need only independent preparations and destructive product readings.

Freeze the other data letters and let $J$ insert the free slot with its independent companions and padding. Let $D_E$ be the linear reduction to this slot conditioned on the padding outcome, discarding other data. Thus $mD_E=E$, $D_EJ=I$ and $0\le fD_E\le E$ for every slot effect $f$. Fix $\|R\|\le1$ and take $T=D_E\mathcal D_R J$. For every $fx=0$ in the definition of $h$, $(fD_E)(Jx)=0$. Hence \eqref{eq:forbidden} gives $h(T)=O(\delta^{1/4})$ uniformly over all frozen letters and slot choices. By hypothesis, changing a single letter changes $E\mathcal D_R z_j$ by at most $O(C\delta^{1/4})$. Chaining at most $s$ changes bounds the difference between any two words. This uses a single fixed register constant throughout the limit.

The row $E-F_j$ vanishes on $z_j$, so \eqref{eq:forbidden} also bounds the difference between $E\mathcal D_R z_j$ and $F_j\mathcal D_R z_j$. Decompose $z_j$ into pure states using any finite convex decomposition. Every summand of positive weight has $F_j=1$. Choose frame realizations for those summands and let $\Gamma_j$ be the corresponding convex average of the matrices in \eqref{eq:gradmass}. By linearity of $\mathcal D_R$, for any two labels $j,l$,
\[
 \|\Gamma_j-\Gamma_l\|_1\le 4\delta+33(1+s C/2)\delta^{1/4},\qquad
 \|\Gamma_j\|_1\le2.
\]
Indeed the chain costs at most $33sC\delta^{1/4}$ before halving, with two further endpoint errors at most $33\delta^{1/4}$ each. Fix all decompositions before taking the supremum. The scalar comparisons hold uniformly in $R$ and the dual norm is the sum of the absolute eigenvalues. No assertion about a common pure decomposition or a pure independent preparation has entered.

Now keep one fixed $\Gamma_l$. Inequality \eqref{eq:overlap} holds for each summand in $\Gamma_j$. Since $\|\Lambda_{F_j}\|\le1$, replacing $\Gamma_j$ by $\Gamma_l$ costs exponentially little for each label. For sufficiently large $N$ this gives
\[
 \frac{2^s}{8192 k^4}
  \le \left\langle\Gamma_l,\sum_j\Lambda_{F_j}\right\rangle
  \le 2D .
\]
The left side grows exponentially and the right side is polynomially bounded. This contradiction proves the theorem.
\end{proof}

\begin{corollary}\label{cor:massdiff}
At every fixed cell width the Lie algebra $\mathfrak g$ of the full cone automorphism group satisfies $m\mathfrak g=E_b^*$.
\end{corollary}
\begin{proof}
The kernel of $h$ is $\mathfrak g$, the two-sided cross-positivity criterion of Schneider and Vidyasagar \cite[Theorem 3]{SV} applied to both signs. For completeness a generator gives zero by differentiating at a minimum. Conversely for $T$ in the kernel, consider $y'=Ty$ from the cone and let $p$ be the Euclidean projection of $y$ onto that cone. The row $p-y$ is positive and kills $p$, so $\langle p-y,Tp\rangle=0$ by scaling. The squared distance has gradient $2(y-p)$, by bounding its increments with the old and new projections. Its derivative along the flow is $2\langle y-p,T(y-p)\rangle$, at most twice the operator norm times the squared distance. The flow stays in the cone. Apply the same argument to $-T$.

If $m\mathfrak g$ is proper, choose a nonzero $z$ annihilated by it. Scalar dilation gives $I\in\mathfrak g$, so $mz=0$. Rescale $z$ to the relative boundary of $\Omega-\Omega$, which contains a neighborhood of zero in $\ker m$. Write $z=x_1-x_0$ there. A nonzero relative supporting functional extends to the full space, attaining its maximum on $\Omega$ at $x_1$ and minimum at $x_0$. Subtract its minimum times mass and divide by its positive range to obtain an interval effect distinguishing this pair. Since $T\mapsto mTz$ vanishes on the kernel of $h$, norm comparison on the finite-dimensional quotient yields $|mTz|\le C h(T)$ for all linear $T$. This contradicts Theorem~\ref{th:grad}.
\end{proof}

\section{Homogeneity and Jordan structure}\label{sec:hom}
\begin{proposition}\label{app:chord}
Every cell cone is homogeneous. It is a Euclidean Jordan cone, simple at each P width. Once this is known, N at a given width is equivalent to simplicity there.
\end{proposition}
\begin{proof}
We give the determinant argument of Nakahira \cite[Proposition 52 and Lemma 54]{Nakahira}. Fix any interior $z$ and maximize $|\det g|$ among linear cone automorphisms satisfying $mgz=1$. Positive maps with this normalization are bounded because an order interval $[-cz,cz]$ contains a basis and $gz$ ranges over a compact base. A maximizing subsequence has an invertible limit since a scalar dilation is feasible. Closedness of the cone, also applied to the inverses, makes this limit feasible. Write $x=gz$ at the maximum. For each $T$ in the Lie algebra, vary $g$ through $e^{tT}g/(me^{tT}x)$. Differentiating the log absolute determinant at zero gives
\[
             (mT)x=\Tr_{\R}(T)/\dim E_b .
\]
By Corollary~\ref{cor:massdiff} these equations determine $x$ uniquely, independently of $z$. Composing one maximizing map with the inverse of another proves transitivity.

A Euclidean Jordan algebra (EJA) is a finite-dimensional real unital commutative algebra with $x^2\circ(x\circ y)=x\circ(x^2\circ y)$ and a positive definite inner product for which every multiplication operator is self-adjoint. Its cone of squares is self-dual for the trace inner product. We use the spectral theorem and classification \cite{FK}. A frame is a decomposition of the unit into mutually orthogonal primitive idempotents. Its length is the rank and the Jordan trace $\tr_J$ assigns one to each primitive idempotent. A strictly positive mass can be put in trace coordinates. If represented by $a$ in the interior, apply the quadratic representation $2L_{\sqrt a}^2-L_a$ to states, with $L_x y=x\circ y$. This self-adjoint cone automorphism takes the unit to $a$.

At a P width the connected compact Lie group gives paths of normalized order automorphisms, hence continuous pure transitivity in \cite[Definition 21]{BUW}. By \cite[Theorem 25 and Corollary 45]{BUW} the cone is a simple EJA cone. To see the base issue in that application, average an interior point under the compact group and use homogeneity to move that average to the canonical unit of the homogeneous cone. The conjugated group fixes the unit and acts transitively on extreme rays. The self-dual kernel in \cite[Proposition 35, Theorem 36 and Corollary 43]{BUW} is invariant under this group and contains an extreme ray. Thus it contains every ray. Connectedness excludes multiple summands.

In trace coordinates distinguishable states have orthogonal supports. Indeed the effect and its complement are represented by positive elements summing to the unit. Certainty puts a state in the face supported on the eigenvalue-one idempotent, and zero puts it in the eigenvalue-zero face, by spectral decomposition and positivity. Thus pairwise capacity equals rank, attained by a frame. At all large P widths there are at least four independent labels, excluding spin factors and the exceptional rank-three algebra. The ambient algebra is $\Herm_r(\mathbb F)$ for $\mathbb F=\R,\C$ or $\HH$.

For any smaller register use the order retraction of Li \cite[Corollary 106.7]{Li}. Insert an independent complement by $J$ into such a large register and discard by $D$. We have $DJ=I$ and $P=JD$ is a positive trace-preserving projection. Its range with inherited order is the smaller cone's space since $J,D$ are positive. Put $h=P(I)$. Every positive output is dominated by a multiple of $h$. Restrict to the support of $h$, which contains the entire range, and set
\[
 R(z)=h^{-1/2}P(h^{1/2}z h^{1/2})h^{-1/2}.
\]
This is a unital positive idempotent since $Ph=h$. It preserves the faithful row $\tr_J(hz)$, using real trace pairing. For any unital positive map $R$ between such Hermitian spaces one has
\begin{equation}\label{square}
 R(z^2)-R(z)^2=\sum_t(tI-R(z))R(p_t)(tI-R(z))\ge0,
 \quad z=\sum_t t p_t
\end{equation}
by spectral resolution. For the idempotent, faithfulness gives equality on fixed points. The fixed space is closed under squares and so under Jordan products by polarization. Spectral polynomials give the inherited positive cone. Conjugating back and normalizing the mass proves the assertion for smaller widths. In particular each cone has a unital realization by a Jordan subalgebra of matrices, so \eqref{square} also applies between these Jordan algebras.

In a direct sum, connected normalized symmetries preserve each component of the pure set and hence each sector mass. Conversely in a simple EJA the connected Jordan automorphism group is transitive on primitive idempotents \cite{FK}, so invariant rows are scalar on a spanning set of normalized pure states.
\end{proof}

This proves the first part of Theorem~\ref{th:main}. The order argument used all interval rows and positivity of their disjoint products. It never needed a physical realization of any of the mass-changing symmetries. Even the availability of the rows can be dropped from the mathematical implication if G counts the full mathematical intervals and the same positivity and contraction laws hold for them.

\section{Consequences for a physical pair}\label{sec:process}
Use the complex and wire conclusions of Theorem~\ref{th:main}, proved in the appendices. They imply local tomography on the physical systems themselves. This statement distinguishes a hidden direction that no selected experiment happens to read from one that does not exist.

\begin{corollary}
Write $u,v$ for the masses of $A,B$, $a=(I\otimes v)\pi$ and $b=(u\otimes I)\pi$. For any pair word $g$ and every $h\in\ker\pi$ one has $agh=0$. The entire output table is determined, also after intervening local events. With \eqref{placement}, a pair channel beside any idle register has a unique placed map. Every implementation of an isolated inverse undoes the placed channel on arbitrary initial correlations.
\end{corollary}
\begin{proof}
The elementary table is injective. Thus equality of the input tables implies equality of the states before the first operation. Product span across the pair and the idle register makes the first identity of \eqref{placement} determine the whole map as $g\otimes I$. Apply this to every branch, and in particular to the inverse. If instead $g^{k_j}\to I$, the corresponding extensions converge to identity by the same formula. This last limit concerns one return and gives no error estimate for indefinitely many approximate returns.
\end{proof}

In particular, inserting a fresh probe, applying a pulse and its isolated inverse, and discarding that probe is the identity on all old data. Discard between the pulse and its inverse need not be harmless. For example, a swap can transfer all the input information to the discarded wire.

Every event has a completely positive complex-linear extension. Indeed its real-linear map on Hermitians extends complex-linearly, and application beside an identical input register is positive on the full matrix cone. Positivity on the unnormalized maximally entangled projector makes its Choi matrix positive. Resolving this matrix into rank-one terms and reshaping each vector gives a Kraus representation by comparing matrix units. The proof imposes a necessary condition on available processes. It does not construct every quantum instrument.

\begin{corollary}[Directional response]
Suppose the words are finite products of designated one-parameter groups $e^{tY}$ on the isolated pair. If some normalized $x$, $z\in\ker v$ and word $g$ satisfy $ag\iota(x\otimes z)\ne0$, then for some designated generator $Y$ the bilinear response $aY\iota(x'\otimes z')$ is nonzero for some normalized $x'$ and $z'\in\ker v$. If some $w\in\ker u$, normalized $y$ and word $g$ give $bg\iota(w\otimes y)\ne0$, the corresponding first-order response to $w'$ at $B$ is nonzero for some generator and input.
\end{corollary}
\begin{proof}
If every first response vanishes, split $B=\R y_0\oplus\ker v$ at a normalized $y_0$. By spanning, $aY=L_Ya$ for a linear $L_Y$ on $A$. Exponentiating and composing shows that $ag$ depends only on the initial $A$ marginal, a contradiction. Apply the same argument with $A$ and $B$ exchanged for the second assertion.
\end{proof}
Only product span and the respective existence of a signal entered these last implications. In the complex realization one can say more. A channel with a channel inverse is unitary conjugation. Indeed the pairwise Kraus products for the composition are scalar matrices by Choi rank one. One nonzero product is invertible, forcing the original Kraus operators to be proportional. A continuous one-parameter group thus has a Hermitian generator $L$ modulo scalars by the Lie algebra of the projective unitary group. Write its interaction part in traceless Hermitian bases as $\sum c_{ij}P_i\otimes Q_j$. For traceless $z$ the first response is
\[
     -i\left[\sum c_{ij}P_i\tr(Q_j z),x\right].
\]
Vanishing for all $x,z$ forces each traceless coefficient matrix to be scalar, hence zero. The same is true in reverse. Thus every generator with a nonzero interaction part witnesses both directions. Neither signal nor any condition on conserved local observables enters the geometric proof.

\section{Why the last two conditions matter}\label{sec:examples}

\subsection{Real systems pass the sector test}
Take real qubits at both sites, real tensor powers and real Kraus instruments with arbitrary state preparations and binary effects. The table retains the symmetric--symmetric part on each split and omits the skew--skew part. Real Kraus maps preserve transpose parity, also for a private circuit, giving both placement identities. Tensor contraction gives \eqref{private}. Connected rotations are pure-transitive and leave only scalar invariant rows. Orthogonal supports give $p_n=4^n$.

Write $X,Z$ for the real Pauli matrices, $J=XZ$, $M=J\otimes J$, $N=Z\otimes I$. The symmetric traceless involution $M$ anticommutes with $N$. The states $(I\pm M)/4$ have identical product tables. Conjugation by $\exp(\pi NM/4)$ takes $M$ to $N$, giving opposite certain answers at the first site. The inverse restores every old correlation. Plane rotations on the pair generate $\mathrm{SO}(4)$ and suffice for both readouts, since a traceless local contrast tensored with the maximally mixed state can be rotated onto the opposite wire by matching eigenbases and correcting the determinant by an eigenvector sign.

At maximum length a real distinguishing decomposition consists of rank-one basis projections, as proved in Appendix~\ref{app:field}. Its pointwise orthogonal stabilizer acts by sign changes. Hence C fails. Ordinary complex qubits with all quantum instruments satisfy the same storage and symmetry tests and also C, by a phase $i$ on one of the sixteen two-cell basis vectors.

\subsection{An odd number of Majorana generators per cell}
We next retain G, P, C and the wire and circuit rules, dropping N. The example uses the familiar parity restriction of fermionic theory \cite{Fermion} and the ordered Majorana word construction in Li \cite[Proposition 100.11]{Li}. Here the two wire types carry different numbers of generators. The whole even algebra is retained. Odd widths are simple, even widths have two sectors, and the physical pair can reveal a hidden direction.

Each wire has a visible complex qubit. Give $A$ one Majorana generator $a_1$ and $B$ two generators $b_1,b_2$. On a list with $s$ wires and $r$ generators use the complex coefficient algebra
\[
       M_{2^s}(\C)\otimes \mathrm{Cl}_r(\C),\qquad
       c_i=c_i^*,\quad c_ic_j+c_jc_i=2\delta_{ij}I .
\]
The physical space consists of Hermitians in its even part, with the positive cone there. Use the normalized visible trace of the empty-word coefficient as trace $\tau$ and densities of mass $\tau(\rho)=1$. Ordered words $c_J$ span by anticommutation and are independent by left signed multiplication on the space with basis indexed by subsets. Indeed adjoining $c_i$ toggles membership with sign $(-1)^{|\{j\in J:j<i\}|}$, and applying distinct words to the empty set gives distinct vectors. This also gives a faithful star representation. The trace is cyclic by word multiplication and faithful since $\tau(x^*x)$ sums the normalized squared Hilbert--Schmidt norms of the coefficients.

For $r\ge1$ the even part of the Clifford factor is isomorphic to $\mathrm{Cl}_{r-1}(\C)$ via the generators $i c_jc_r$, $j<r$, by the relations, generation and dimension. Also $\mathrm{Cl}_{m+2}\simeq\mathrm{Cl}_{m}\otimes M_2(\C)$ by sending the earlier generators to $c_j\otimes Z$ and the final two to $I\otimes X,I\otimes Y$ with the usual Pauli matrices. The images generate and the dimensions agree. Starting with $\C$ and $\C\oplus\C$, this gives one matrix block for odd $r$ and two equal blocks for positive even $r$. The two summands have equal trace weight since changing the sign of one generator reverses the central volume element and preserves $\tau$.

\paragraph{Composition on arbitrary cuts.}
Embed disjoint even elements by their labelled words. They commute, independent densities multiply, and the scalar trace factors. Relabel the generators themselves, including the sign to restore word order. These star isomorphisms preserve trace and transport arbitrary correlations. Discard is trace restriction to the retained subalgebra, equivalently deletion of terms with nonempty discarded word and normalized visible partial trace. A destructive test with $0\le f\le I$ on a discarded part leaves the unique density pairing against every retained $g$ as $\tau(\rho fg)$. It is positive by commutation and trace duality. This includes all interval effects. Independent substitution \eqref{private} holds by expanding ordered words. An even test with an even private input kills odd old words on its own part. On even words in each part, trace factorization gives exactly the product of the contracted tests.

Allow even unitary conjugations, the preceding preparations, tests, discards and relabellings, and circuits generated from them. To track a local realization even on hidden inputs, extend each primitive to the full coefficient space by the same formulas, contracting discarded factors against the scalar trace. These are parity-preserving linear maps. A full word on a cut is a product of an ordered word on each side with the reordering sign. The extended map on one side acts there with the other word unchanged. This holds for conjugation because the implementing element is even, for insertion by the same parity rule and for trace contraction because an odd discarded word pairs to zero with an even test. Thus disjoint maps commute, with the same signs in either order. Composition, private inputs, classical mixing and conditioning preserve this description. The table on a cut is exactly the even--even component by trace pairing. A joint even input also has an odd--odd component, which remains invisible under a local realization. Both equations \eqref{placement} follow separately for each realization.

\paragraph{Storage, symmetry and leakage.}
There are $3n$ Majoranas and $2n$ visible qubits on $n$ cells. For odd $n$ the matrix order is $2^{(7n-1)/2}$. For even $n$ the two orders are each $2^{7n/2-1}$. Orthogonality gives $p_n=2^{\lfloor7n/2\rfloor}$. Connected unitary conjugations act transitively on pure states at all odd widths. At even widths the two sector masses are separately invariant under the connected normalized cone group. On two cells the 128 basis projections in the two order-64 blocks form a maximum code by orthogonality. A diagonal phase $i$ on one vector fixes every row and its square changes a superposition inside that block.

On $AB$ the algebra is $M_8(\C)$. The densities $I\pm i a_1 b_1$ agree on all product tests, since each nonconstant term has odd degree on each side. A unitary conjugation takes the traceless involution $i a_1 b_1$ to visible $Z$ on $A$, producing opposite certain answers. A finite basis of traceless Hermitian Hamiltonians generates all special unitary conjugations by the inverse function theorem and connectedness. The orbit of any nonzero traceless Hermitian spans all traceless Hermitians, since an invariant subspace multiplied by $i$ is an ideal in the simple Lie algebra $\mathfrak{su}(8)$. Hence every nonzero local contrast with a fixed normalized companion can be read at the opposite wire for some word. A nonconstant local row also varies along the orbit of a nontracial product state. Thus adding both readouts and excluding conserved local scores would not restore sender protection in this example.

\appendix
\section{Composition without assuming a field}\label{app:composition}
\begin{theorem}[Three possibilities for simple registers]\label{th:tri}
Assume the register and additional composition rules. Put $D_n=\dim E_n$ and assume $\gamma=\liminf_{n\to\infty}(\log D_n)/(n\log n)=0$. Suppose every $E_n$ has a simple Euclidean Jordan cone in trace coordinates, of rank at least four. Then either all cell lists are ordinary complex matrix tensor powers, or their real associative algebras are the ordinary real tensor powers of $M_d(\R)$ or $M_d(\JH)$ with states on the self-adjoint parts. In the latter two cases the two-cell cone is real. The alternatives refer to cells before resolving the elementary wires.
\end{theorem}
The proof occupies Appendices~\ref{app:composition}--\ref{app:field}. We use neither P nor N in this conditional result. We will obtain generation of the full register algebra by two disjoint parts. The permission to group cells will be important in Appendix~\ref{app:grouping}.

\subsection{Embedding the observables}
A simple Euclidean Jordan algebra of rank $r\ge4$ is $\Herm_r(\mathbb F)$ with $\mathbb F=\R,\C$ or $\JH$. Its standard complex matrix size $e$ is $r,r,2r$, respectively. Write $\tr_J=(r/e)\Tr_{\C}$ on the represented Hermitians and use the real pairing for products. Thus $r^2/2\le D\le2r^2$. Distinguishable states must be supported in opposite $1,0$ eigenspaces of their distinguishing effect. Orthogonal primitive rays attain the rank bound. Consequently the pairwise code size is $r$, which together with $D_n\le2r_n^2$ proves $\gamma=0$ under G. Rank is nondecreasing by padding and $r_{a+b}\ge r_a r_b$ by preparing independent labels.

For later use the next argument also works on nonsimple Jordan lists if G holds. An interior product on lists of sizes $a,b$ cannot be singular. Otherwise every independent preparation is dominated by a multiple of it. A kernel projection vanishes on all these products and is certain on some state $p$. Prepare $l$ copies of $p$, permuting just their $b$-parts. Any two distinct permutations differ at some matched pair. The same projection on those slots reads one on a matched source and zero on the two independent parts in the other preparation. This gives $l!$ pairwise distinguishable messages. Monotonicity and $l=\lfloor n/(a+b)\rfloor$ force $\gamma\ge 2/(a+b)$, a contradiction. For nonsimple lists under G use $l!\le K_0^{l(a+b)}$ instead, also impossible for all $l$. No joint decoder was used. Compare the related support count in \cite[Corollary 118.2]{Li}.

Let $j_S$ be the trace adjoint of keeping $S$, and $E_y$ the adjoint of adjoining an independent normalized complement $y$. They are positive unital and $E_yj_S=I$. For interior $y$, $E_y$ is faithful on positives by the interior-product result. Applying \eqref{square} twice gives
\[
 a^2\le E_y(j_S(a)^2)\le E_yj_S(a^2)=a^2.
\]
Thus $j_S$ preserves squares. Disjoint images of projections commute and multiply to the joint question. Indeed a four-outcome joint binary test decomposes one projection into contributions supported in the two opposite corners of the other. Its yes-yes part is their product. Spectral linearity gives the same rule for rows. For \emph{every} $y$, even singular, the square inequality is now an equality on $j_S(a)$. In the inequality for $j_S(a)+tb$ the constant term is zero, so testing both signs of $t$ against any positive row kills the linear term. Thus
\[
 E_y(j_S(a)\circ b)=a\circ E_y(b),\qquad a\circ b=(ab+ba)/2. \tag{1}
\]

\paragraph{Representation details.}
For a unital Jordan embedding into complex matrices write the images of the diagonal units as orthogonal blocks. The Hermitian rectangle $H_{ij}(u)=e_{ij}u+e_{ji}\bar u$ has only its $ij,ji$ blocks, by multiplying in the Jordan sense with the diagonal projections. Squaring at $u=1$ identifies the blocks unitarily. Fix these identifications through the first index. If $T_{ij}(u)$ denotes the upper ordered block, use both orders with $T_{ji}(\bar u)=T_{ij}(u)^*$. Twice the Jordan product of $H_{ij}(u)$ and $H_{jk}(v)$ is $H_{ik}(uv)$ for distinct indices, giving
\[
 T_{ij}(u)T_{jk}(v)=T_{ik}(uv).
\]
First set both arguments to one, then each separately. All $T_{ij}(1)=I$ and all maps are a common real $*$-representation of $\mathbb F$. For $\C$ diagonalize the image of $i$, with eigenvalues $\pm i$. For $\JH$ the image of $j$ exchanges these eigenspaces and squares to $-I$, yielding paired standard copies. The real case has only copies of the defining representation. Hence complex Hermitians embed as $a\otimes I_{s_+}\oplus a^{\mathsf T}\otimes I_{s_-}$, the other two types by one orientation. The sum of multiplicities is the ratio of complex sizes.

The real algebra generated by each standard image is $M_r(\mathbb F)$, by isolating off-diagonal entries with diagonal units. Its self-adjoint part is the Jordan image. In any embedding it maps by a real $*$-homomorphism, allowing complex conjugation on some copies. Thus normalized traces are preserved and Hermitian parts of words pass through the inclusion, even when ordered complex products would not. In particular a transpose copy on Hermitians acts by entrywise conjugation on general real-algebra words. Each unamplified standard image generates the entire complex envelope over $\C$. For a direct sum of matrix types of ranks at least four, the summand units split the target into orthogonal corners. The same argument there shows that the Hermitian part of the generated real algebra is exactly the Jordan image. A normalized cone automorphism is Jordan, by the square inequality applied to its unital adjoint and its inverse and then trace invariance. The same rectangle argument inside the original algebra gives orthogonal, unitary (possibly followed by conjugation), or compact symplectic implementations. Automorphisms of the quaternions rotate their three imaginary axes and are inner.

\section{Why one interchange must act locally}
\paragraph{Omit a spectator.} Write $e_n$ for complex size. Since $D_n\ge e_n^2/8$, there are arbitrarily large $M\ge23$ with $e_M/e_{M-1}<M-4$, since otherwise telescoping gives factorial growth. Fix such an $M$. Omit cell $i$ and call the remainder $S$. The alternating group on $S$ acts by inner conjugations on both matrix envelopes, since its simplicity forbids nontrivial conjugation parity. The commutant of $j_S$ is one or two full complex multiplicity algebras. In the mixed case this follows by separating the two orientations using products of symmetric matrix units and one imaginary unit. Simplicity also prevents interchanging the summands.

The action on each multiplicity algebra is trivial. Otherwise it is faithful. Restrict to $S_k$, $k=M-3$, correcting odd permutations with two unused letters. A projective representation faithful on $A_k$ requires dimension at least $k-1$ here by the dimension argument of Li \cite[Theorem 108.6]{Li}. To check, lift transpositions to unitary involutions. Disjoint ones commute up to a common sign by conjugacy. In the negative case take $2\lfloor k/4\rfloor$ disjoint lifts in pairs. Multiply each pair and then by $i$ to obtain commuting involutions. The first lift of each pair flips its own joint sign and no others. This costs $2^{\lfloor k/4\rfloor}\ge k-1$ for $k\ge20$. In the positive case the cube of each adjacent product is scalar and equals its inverse by conjugation. Choose signs successively to make those cubes one. The Coxeter relations give an ordinary representation with a constituent other than the trivial or sign. The branching rule \cite{Sagan} gives dimension at least $k-1$. At sizes five and six the hook formula gives minima four and five after excluding rows and columns. For a nonrectangle of size at least seven remove one corner retaining a nontrivial shape and use at least one other removal. A rectangle has two nontrivial removals after the first, giving at least $2(k-3)$. Both cases contradict the multiplicity bound.

\paragraph{The sign problem.}
An even permutation implementer on the big register thus lies in the bicommutant. Here implementers are initially complex unitaries in the envelope. We have yet to show that a suitable lift belongs to an embedded physical row space. For a double transposition $g$ on a complex $S$, choose Hermitian involutions for its small and large implementations. By covariance the large one, up to sign, has blocks $V_g\otimes I$ and $\epsilon V_g^{\mathsf T}\otimes I$. The relative sign, if needed, is common to all double transpositions by conjugacy in $A_{M-1}$. In conjugating, the large blocks act by the small unitary and its complex conjugate up to phases, since their quotients by those matrices commute with full matrix algebras. The phases cancel under conjugation, and $\bar U V^{\mathsf T}U^{\mathsf T}=(U V U^*)^{\mathsf T}$. The class does not split in the alternating group since an odd transposition in the support centralizes the double transposition. On a real or quaternionic $S$, take small lifts in the orthogonal or symplectic group. Their squares may be $-I$, but are real scalars with the same sign by conjugacy. The large lift in the single orientation is the small one with multiplicity up to phase.

For disjoint double transpositions $g,h$ the lifts commute. The sign acquired on conjugating the lift of $g$ by the complementary alternating group is a character of a perfect group, hence one. There are at least five complementary letters. In the orthogonal or symplectic case, writing $V_g^2=V_h^2=\eta I$ gives $V_g^*=\eta V_g$, $V_h^*=\eta V_h$. In complex type $(V_g V_h)^{\mathsf T}=V_g^{\mathsf T}V_h^{\mathsf T}$ by commutation. The product of the two small lifts is therefore a Hermitian involution in the small algebra, even for two negative squares. The two blocks of the product in complex type, suppressing multiplicities and an overall sign, are $V_gV_h$ and $\epsilon^2 V_g^{\mathsf T}V_h^{\mathsf T}=(V_gV_h)^{\mathsf T}$. Its image implements the product on the large register. A single double transposition would not justify this conclusion.

\paragraph{Intersection and descent.}
Four disjoint transpositions move eight cells $R$. Their fixed large Hermitian implementer is unique up to sign and belongs to every omission image outside $R$. For a subset $T$ the projection onto $j_T$ is dual to discarding the complement and inserting the same independent single-cell blanks there. The projections satisfy $P_TP_L=P_{T\cap L}$ by the register rules, giving intersection exactly $j_R$. Indeed the dual resets fix precisely those rows pulled back from the retained list. In either order, the final preparation uses the original marginal on the intersection and the same independent blanks elsewhere. Compare \cite[Eq.~(117.4)]{Li}. Thus the implementer is $j_R(F)$ for a Hermitian involution $F$. The identity $FXF=2F\circ(F\circ X)-F^2\circ X$ descends through every Jordan embedding, giving correct conjugation on intermediate lists by injectivity. Transport one chosen $F$ by ordered relabelling to exchange two four-cell bundles. Its own swap fixes it since $F^3=F$. Only interchange of the two bundles is needed to remove the ordering ambiguity. Each bundle has a fixed internal order. Two cutoffs give implementers on the same eight cells differing at most by sign. All arguments through a given cutoff use one choice.

\subsection{Recovering rank from a signed test}
Until the end of this section count four-cell bundles, with ranks $r_j$ and orders $e_j$ in these units. In a fixed cutoff $M$ use only lists with $4j\le M$ and compare two $j$-lists only for $8j\le M$. Put $\omega=I/r_1$ and choose the sign so $\alpha=\tr_J(F(\omega\ind\omega))\ge0$. Let $F^{(j)}$ be the product of the $j$ disjoint matching exchanges of two $j$-bundle lists. This observable implements their interchange. Equation (1) and
$F^{(j)}\circ j_1(a)=F^{(j)}\circ j_2(a)$ imply
\[
 B_j(x,y)=\tr_J(F^{(j)}(x\ind y))=\beta_j\tr_J(xy). \tag{2}
\]
Indeed $F^{(j)}$ is a Hermitian involution since the matching factors commute. Conjugation exchanges the two embedded copies of every $a$, giving the displayed equality of Jordan products. By (1), $B_j(a\circ x,y)=B_j(x,a\circ y)$ first on states, then by linearity. Thus moving the Jordan multiplier from one input to the other shows the representing map commutes with all Jordan multiplications. Evaluating it on $a=a\circ I$ makes it multiplication by some $h$. Then $[[h,a],x]=0$ for all $a,x$. The complex envelope has scalar commutant and commutators have trace zero, so $h$ is scalar. We have $\beta_1=r_1\alpha$, $|\beta_j|\le1$ by a pure input.

Conjugation relabels the pair involutions exactly. For $s=(i\,j)$ one has $F_{ij}F_{kl}F_{ij}=F_{s(k)s(l)}$ by the exact action on rows, including when a bundle is shared. Taking adjacent transpositions gives the braid relation with the same right hand side in either order. The braid and disjoint relations together with involutivity give a genuine representation $U_\sigma$ of the symmetric group. With $s_j=\omega^{\ind j}$,
\[
 (r_j/e_j)\Tr_{\C}(s_j U_\sigma)=\alpha^{j-\#\operatorname{cycles}(\sigma)}. \tag{3}
\]
To delete $k$ in a nontrivial cycle write $\sigma=(i\,k)\eta$ with $\eta$ fixing $k$. The expectation is real by inversion conjugacy and $s_j$ commutes with both lifts. Replace the product inside that expectation by $F_{ik}\circ\operatorname{Re}U_\eta$, where $\operatorname{Re}$ takes the Hermitian part. Indeed taking the real part first symmetrizes with $U_\eta^* F_{ik}$, and either ordering in trace gives the same answer by cyclicity and commutation of the weight. The Hermitian part $\operatorname{Re}U_\eta$ is the embedded word's Hermitian part from the omission list. Inserting $\omega$ at $k$ evaluates $F_{ik}$ to $\alpha I$ by (2), since $\beta_1\tr_J(x\omega)=\alpha\tr_J(x)$. On the remaining slots this identity follows by reducing to $i$ before appending the independent $k$. Equation (1) removes $k$. Fixed points delete with factor one. This proves (3), even for singular $s_j$.

The absolute calibration is independent of the cutoff. On eight cells any two Hermitian involutions implementing the same exchange differ at most by sign, since their product commutes with the full complex envelope. Our choice of sign therefore fixes $\alpha$ for all cutoffs.

If $\alpha=0$ the $j!$ matrices are orthonormal in the possibly degenerate complex trace form with weight $s_j$, so $j!\le e_j^2$. A semidefinite form suffices for orthonormal vectors to be independent. Compare the regular character in \cite[Theorem 122.1]{Li}. This cannot hold through arbitrarily large cutoffs when $\gamma=0$, by monotonicity of rank and taking $j=\lfloor n/4\rfloor$ in original cell units.

Suppose $\alpha>0$. Apply (3) on $2j$ bundles to the $j$ disjoint transpositions exchanging the two halves. By (2),
\[
                 \beta_j=\frac{\alpha^j}{\tr_J(s_j^2)}>0 .
\] Compare an arbitrary correlated old state on lists $A,B$ with separately supplied $y,z$ on their copies. The two disjoint exchanges against those references give the rows $\beta_a y,\beta_b z$. By \eqref{private} on the old state their joint row is the product of the embedded rows. Exchanging the whole lists gives the same statistic. Trace duality therefore implies
\[
 \beta_{a+b}(y\ind z)=\beta_a\beta_b\,j_A(y)j_B(z). \tag{4}
\]
This uses signed combinations of binary outcomes. It equates destructive rows in a closed circuit only. Put $y,z$ equal to identities by bilinearity and take traces, which gives $\beta_{a+b}r_a r_b=\beta_a\beta_b r_{a+b}$. Start with $\beta_1/r_1=\alpha$. Equation (4) on the identities now gives the ordinary tracial product recursively, so
\[
 s_j=I/r_j,\qquad \beta_j=r_j\alpha^j,\qquad r_j\le q^j,\quad q=1/\alpha. \tag{5}
\]
These hold for $2j$ through the available cutoff. In particular $\alpha$ is now the normalized trace of the two-bundle involution, at least $1/r_2$ since the trace of an involution is an integer.

The alternating average of the representation is an orthogonal projection in the Jordan algebra, since inverse words occur with the same sign. Its normalized trace is
\[
 \frac1{j!}\prod_{i=0}^{j-1}(1-i/q)
\]
by (3)--(5), inserting a letter as a singleton or into a cycle. Compare \cite[Lemma 120.1]{Li} and \cite[Proposition 3]{Sch} for closely related cycle counts. Since $q$ is fixed, each $j$ can be tested by choosing a cutoff $M\ge8j$. A noninteger $q$ gives a negative value at $\lfloor q\rfloor+2$. For integral $q$ the value at $q$ is $q^{-q}$. Its positive \emph{Jordan} rank is integral even in quaternionic type. Thus $r_q=q^q$ and $r_{kq}=q^{kq}$ by (5) and the product lower bound. These are intrinsic ranks, independent of which sufficiently large cutoff was used. Returning to original cells, for $L=4q$ we have
\[
                         r_{kL}=r_L^k\qquad(k=1,2,\ldots). \tag{6}
\]
Rank equality by itself has not yet given product span.

\section{How the field is selected}\label{app:field}
\paragraph{Three fields at saturated sizes.} Call the multiples of $L$ in (6) saturated. No saturated size $n$ can be quaternionic. Two copies would require commuting unital images of $M_{2r_n}(\C)$ in the complex envelope at $2n$, so that envelope would have size at least $4r_n^2$, whereas $e_{2n}\le2r_n^2$. Here the representation result gives full defining copies and the tensor product of the generated complex algebras is simple. A complex saturated size forces $2n$ to be complex. Indeed real type has fewer than $r_n^4$ real dimensions at $2n$, contrary to the injection by independent tests. Two complex sizes related by doubling thus have product span across that cut. Iterating and discarding independent padding gives product span at \emph{every} smaller split. A padded state reduces to the original state and spanning products reduce to products. This step is justified for equal dimensions of vector spaces, and would fail for equality of ranks alone.

\subsection{The real alternative and the algebra left by a cut}
Suppose every saturated size is real. Split a saturated $2n$ into equal saturated halves $U,V$. Their generated real associative algebras are full real matrix algebras. They commute, so their tensor product injects by simplicity and exhausts the ambient real matrix algebra by (6). Use ordinary real factor coordinates. For each nonempty sublist $S$ write $\mc A_S$ for the real associative $*$-algebra generated by its embedded rows. Its symmetric part is exactly those rows by the representation calculation above.

\begin{lemma}[Recovering the missing skew matrices]\label{le:skew}
If a real matrix $*$-algebra $B$ has symmetric part exactly the embedded rows of a simple list $S$, then $B=\mc A_S$.
\end{lemma}
\begin{proof}
For skew $K\in B$ and symmetric $x\in B$, $[K,x]$ is symmetric. By the product rule $[K,\mc A_S]\subseteq\mc A_S$. For skew $a\in\mc A_S$, $Ka+aK$ is symmetric too, so $Ka\in\mc A_S$. The standard real plane rotations $a_{ij}=(e_{ij}-e_{ji})/\sqrt{r_S-1}$ with $i<j$ in the source real associative algebra have $\sum a_{ij}^2=-I$ in all three fields. This identity holds in the representation. Thus $K=-\sum(Ka_{ij})a_{ij}\in\mc A_S$.
\end{proof}

Let $S\subseteq U$ and $T\subseteq V$ be nonempty. Since $\mc A_{S\cup V}$ contains the entire second factor, it has form $B\otimes M_{r_n}(\R)$. Multiplication on both sides by matrix units of the second factor extracts every individual coefficient. The symmetric part of $B$ is the intersection of the row images on $S\cup V$ and $U$, identified in the first factor. The reset argument makes this exactly the row image on $S$. Lemma~\ref{le:skew} gives $B=\mc A_S$. Apply the same argument with the halves reversed. The resulting two algebras intersect in $\mc A_S\otimes_\R\mc A_T$ by linear complements. The algebra $\mc A_{S\cup T}$ lies in that intersection and contains the two generating factors. Therefore
\[
              \mc A_{S\cup T}=\mc A_S\otimes_\R\mc A_T. \tag{7}
\]
One can place any two disjoint lists in opposite halves. Inclusions respect real words by the representation calculation. Iterating (7) proves real associative tensor generation at every width. This is a conclusion about the actual embedded observables.

A complex cell in (7) would give two complex summands on its square, since $\C\otimes_\R\C\simeq\C\oplus\C$. Equivalently the two central imaginary units give a central symmetric involution with both signs. This contradicts simplicity. Real cells remain real. For quaternionic cells $\JH\otimes_\R\JH\simeq M_4(\R)$ by $a\otimes b:z\mapsto az\bar b$. The sixteen basis operators are orthogonal for the real matrix trace pairing and conjugation gives adjoint. Thus odd lists are quaternionic and even ones real. This proves the asserted algebraic alternatives. It remains to determine the normalization of independent preparations.

\paragraph{Normalization and the scope of the trichotomy.}
On two saturated real blocks the product of the trace states is tracial by (5), grouping original four-cell bundles. This holds in any rearrangement. On an arbitrary sublist of such a union the tracial state restricts to the tracial state by preservation of normalized trace. Keeping $S$ and $T$ from opposite blocks gives tracial insertion on their union. Dualize (1) in each slot. Starting with tracial inputs gives, on arbitrary Hermitians,
\[
 x\ind y=\frac{r_S r_T}{r_{S\cup T}}\,j_S(x)j_T(y).
\]
The same argument applies with large complex saturated blocks. This normalization uses the individual Jordan traces, including when two quaternionic blocks have real product of rank $4r_Sr_T$. The Jordan types in the real branch are concrete possibilities for registers. For example take real matrix $*$-algebras and their real tensor powers, use the self-adjoint positive cones, normalized trace as the reference functional, density relative to that trace, positive real completely positive instruments and the product trace for discard. Real matrix realization gives the placement rules. The trichotomy classifies the state and product rules. It makes no claim of dynamical controllability.

\subsection{Opening the complex cells}
In the complex case all widths are themselves complex. To see this carefully, take arbitrarily large complex saturated blocks. For smaller $S,T$ in opposite blocks the product-span argument gives $D_{S\cup T}=D_S D_T$. Thus for each fixed $a$ we have $D_{ka}=D_a^k$. If some $E_a$ were quaternionic, $D_a=r_a(2r_a-1)>r_a^2$, so this observation alone need not exclude it. Instead use the representation sizes for $k$ commuting copies of that algebra in a sufficiently large \emph{complex saturated multiple of $a$}. Such multiples exist because once $b$ is complex saturated, any saturated multiple $kb$ is complex by dimension of the product injection and exclusion of quaternionic type. The required complex size is at least $(2r_a)^k$, inconsistent with $D_a^k$. For real type it is at least $r_a^k$, also impossible since $D_a<r_a^2$. Thus every cell list is complex.

For a single cell in a list, its two possible multiplicities have sum $r_{n-1}$ by product span. The commuting complement needs complex dimension at least $r_{n-1}^2$ in the commutant, whose dimension is $s_+^2+s_-^2$. Thus only one orientation occurs. Taking successive commutants gives ordinary matrix factors. At width three and above a transposition fixes a third factor pointwise, excluding an anti-automorphism since the complex-linear extension would reverse multiplication there. All factor orientations therefore agree by swapping. Choose the common orientation globally. The inclusion of a two-list into three has only one orientation by restriction to a single factor, settling width two. Products of rows now specify all joint coordinates.

For the wire assertion, label the input positions $A_1 B_1 A_2 B_2$. Let $\sigma$ interchange the $B$ wires and let $D_1$ keep \emph{both positions of the first output cell}. The map $D_1\sigma$ on the full two-cell space is onto the physical pair. Indeed a preimage of $w$ is $\sigma^{-1}(w\ind z_0)$ for any normalized second cell $z_0$. By consistency of reduction on independent inputs,
\[
 D_1\sigma(z\ind w)=z_{A_1}\ind w_{B_2},
\]
using input labels on the right. Since cell products span the domain, wire products span the pair. Thus $\iota_{A|B}$ is onto and $\pi_{A|B}\iota_{A|B}=I$ gives $\ker\pi_{A|B}=0$.  Questions on $A,B$ in opposite cells commute and multiply. Conjugating by the $B$ relabelling gives that property in one cell because a Jordan automorphism preserves commuting products. The generated complex $*$-algebras commute and jointly span the full algebra. They are complementary factors since each center is scalar, and a proper subalgebra of the commutant could not generate everything. If their orders are $d,s$, their original row dimensions are at most $d^2,s^2$ and their product is $d^2s^2$, so both are full. Reduction is onto the positive cones by padding. Thus the represented local rows are positive exactly when their embeddings are positive. Duality gives the ordinary local cones. Padding and discarding also give the usual cones on unequal lists: any elementary list embeds by independent padding in a balanced list, and product rows on the balanced list pull back under this insertion to scalar multiples of product rows on the given list. They separate there by injectivity of insertion, and independent products give the opposite dimension inequality. Thus the product coordinates are full. Reduction acts by ordinary partial trace since it does so on all product readings. It is onto the physical cone by padding and onto the matrix cone by ordinary partial trace. The two cones therefore coincide. This proves Theorem~\ref{th:tri} and, in the complex case with wire rules, the coordinate assertion.

\paragraph{One finite phase.}
At maximal cardinality a distinguishing decomposition in a rank-$r$ matrix cone consists of the $r$ primitive frame projections. Each effect has trace at least one by certainty and the sum has trace $r$. Equality and positivity force a rank-one projection on each encoded ray. In a real matrix cone an orthogonal transformation fixing all the probabilities must fix each projection. It is a diagonal sign matrix in that frame, so its conjugation squares to identity. Both noncomplex branches have real $E_2$. Hence C excludes both. The field test is on the \emph{two-cell} register. A one-cell phase alone could be quaternionic.

\section{Testing for sectors on a fixed grouping}\label{app:grouping}
Here we complete the tensor assertion in Theorem~\ref{th:main}. The passage from grouped cells to individual cells matters even though every smaller register is already Jordan.

\begin{proposition}
Assume the register and additional composition rules and G. Suppose every cell list has an EJA cone and that the cones on every multiple of $b_0$ are simple. Then every cell list is simple.
\end{proposition}
\begin{proof}
Enlarge $b_0$ by a fixed factor if necessary so a block has at least four distinguishable labels. The grouped lists obey G with constant $K_0^{b_0}$ by padding and repetition. They satisfy Theorem~\ref{th:tri} since their simple cones have rank at least four and $D_n\le2p_n^2$ in grouped units. We need no P assumption at a multiple of $b_0$.

Every smaller list is a retract of a large simple matrix list, so has a realization by a Jordan subalgebra of matrices as in Proposition~\ref{app:chord}. By G and the factorial code in Appendix~\ref{app:composition}, all products of interior states are interior. Equation~\eqref{square} and the faithful adjoint argument there therefore give unital Jordan embeddings $j_S$ even on ungrouped lists. In particular disjoint projections commute and their joint reading is the matrix product in a common containing matrix register. Inclusions on nested lists compose by discard. We write $j_S$ also for its row image.

\paragraph{Complex grouped lists.}
Choose any sufficiently large grouped list $U$, and split it into nonempty complementary lists $S,T$. Keep $S$ from one copy of $U$ and $T$ from a second copy. Reduction is onto $U$ by padding and relabelling, and sends products into products. Product span on the double of $U$ thus gives product span across $S|T$. In $U$ the two commuting row images have products spanning all Hermitians. A central projection of a simple sector of $S$ would commute with both images, hence with every matrix. Its image is therefore zero or identity. Injectivity excludes a nontrivial sector.

\paragraph{Real saturated lists.}
In either other branch choose two equal arbitrarily large real blocks $U,V$ with ordinary real tensor algebra $M\otimes_\R M$ on their union as in Appendix~\ref{app:field}. For a nonempty proper $S\subset U$ choose $T\subset V$ with $|T|=|U|-|S|$. Then $W=S\cup T$ is simple by size and relabelling.

Let $\mathcal D$ be the real associative algebra generated by $j_{S\cup V}$. The unital inclusion from $V$ projects injectively into each simple Jordan summand on $S\cup V$, since its kernel is an ideal and the unit survives. A frame gives at least $r_V\ge4$ orthogonal nonzero idempotents in each summand. Thus all summands are matrix types and the rectangle calculation gives $\mathcal D_{\rm sym}=j_{S\cup V}$. Since $\mathcal D$ contains $I\otimes M$, matrix-unit extraction gives $\mathcal D=B\otimes_\R M$ for a transpose-closed algebra $B\subset M$. The reset intersection is
\[
 B_{\rm sym}\otimes I=j_{S\cup V}\cap j_U=j_S.
\]
If $S$ has more than one sector, write the image of a sector unit as $p\otimes I$. Each symmetric $x\in B$ commutes with $p$, since the sector decomposition splits $x$ into the two opposite diagonal corners. For skew $K\in B$ the commutator $[K,p]$ is symmetric in $B$ and off-diagonal relative to $p$. Since it commutes with $p$, it vanishes. Thus $p\otimes I$ is central in $\mathcal D$. It belongs to $j_W$ by nesting and commutes with $j_W\subseteq\mathcal D$. Its two corners would split $j_W$ into nonzero ideals, contradicting simplicity. This proves the assertion for arbitrary $S$.
\end{proof}

Apply Proposition~\ref{app:chord} and N on the indicated multiples to obtain the hypotheses of this proposition. The original cell with four labels now has rank at least four. Apply Theorem~\ref{th:tri} to the original cells, and use C on their square, with the wire argument of Appendix~\ref{app:field} when appropriate. This finishes Theorem~\ref{th:main}.

\clearpage
\section*{Formal verification and reproducibility}\label{sec:verification}
\addcontentsline{toc}{section}{Formal verification and reproducibility}
The \href{https://github.com/jlinder8787/quantum-geometry-from-finite-storage/releases/tag/lean-v1.0.0}{Lean~4 supplement (lean-v1.0.0)} verifies both directions of Lemma~\ref{zero}. This revision adopts the proof developed during formalization. Choosing the length of the second group first lets us dispense with the equal-group estimate in \href{https://hexagonmath.org/2701.02418v1}{version 1.0.2}.

The declaration \texttt{Separation.Cuts.finite\_separation} uses the linear cut maps of Section~\ref{sec:setting}. For a register of width $n$, the $t$th power has width $nt$. The spans $Z_{x^t},Z_{y^t}$ are taken in the full real dual at that width. The effect and its complement are positive on the entire cone, including correlated inputs. The two existential copy counts may differ. The argument uses neither G nor P. The availability of every interval effect as a destructive binary test gives the conclusion its operational meaning.

The supplement pins Lean and Mathlib to v4.19.0. From the extracted project directory run \texttt{lake exe cache get} followed by \texttt{bash check.sh}. The check imports the theorem in a separate file and audits its dependencies. The only reported axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Use of artificial intelligence.}
OpenAI language models were used extensively for mathematical development, literature searches, drafting, attempts at refutation, computational checks and the Lean formalization. Anthropic Claude also assisted with critical review of the earlier manuscript. Formal verification covers Lemma~\ref{zero} alone. The remaining proofs have not been formally verified. Finite calculations are not used to establish their general validity.

\end{document}